\documentclass[11pt]{article}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{xcolor}
\usepackage[margin=1.08in]{geometry}
\usepackage{enumitem}
\usepackage[
  colorlinks=true,
  linkcolor=magenta,
  citecolor=cyan,
  urlcolor=magenta,
  pdftitle={Hecke generation and specialization for affine spherical homogeneous spaces},
  pdfauthor={}
]{hyperref}

\setlist[enumerate]{leftmargin=2.2em,itemsep=2pt,topsep=4pt}
\setlist[itemize]{leftmargin=2em,itemsep=2pt,topsep=4pt}
\allowdisplaybreaks
\numberwithin{equation}{section}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]            
\newtheorem{proposition}[theorem]{Proposition}    
\newtheorem{lemma}[theorem]{Lemma}                

\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}            
\newtheorem{construction}[theorem]{Construction}  
\newtheorem{setup}[theorem]{Set-up}               

\theoremstyle{remark}

\title{Hecke generation and specialization for affine spherical homogeneous spaces}
\author{Haoshuo Fu}
\date{30 November 2026}

\providecommand{\Cb}{\mathcal C_{\mathrm b}}
\providecommand{\OO}{\mathcal O}
\providecommand{\IC}{\mathrm{IC}}
\providecommand{\Rep}{\operatorname{Rep}}
\providecommand{\Hom}{\operatorname{Hom}}
\providecommand{\End}{\operatorname{End}}
\providecommand{\Gr}{\mathrm{Gr}}
\providecommand{\Bun}{\mathrm{Bun}}
\providecommand{\pH}{{}^{p}\!H}
\providecommand{\dualG}{\check G}
\providecommand{\vac}{\delta}
\providecommand{\valmon}{\Gamma_X}

\begin{document}
\maketitle

\begin{abstract}
Let \(X=H\backslash G\) be a smooth affine spherical homogeneous space of connected reductive groups, with connected stabilizer in the open Borel orbit. Over the complex numbers every orbit intersection complex on the loop space occurs, up to shift, as a summand of a single Hecke translate of the basic arc. The translates generate the bounded-support equivariant category. For a split arithmetic model, one finite exceptional set suffices to compare every graded orbit multiplicity with its Betti value, for all geometric finite fibers and all invertible coefficient primes. Under split rational Cartan data we also determine Frobenius on the multiplicity spaces. The splitting comes from the partial trace of a projector whose rank can be computed before generation is known. The main result of this paper was obtained using the Pharos system.
\end{abstract}

\tableofcontents

\section{Introduction}\label{sec:01-introduction}

Let $G$ be a connected complex reductive group and $H$ a closed connected reductive subgroup. We study the space of Laurent loops in the affine spherical homogeneous space $X=H\backslash G$. We assume that the stabilizer of a point in the open Borel orbit is connected. We use the ordinary cotangent polarization and normalize dimensions by an invariant volume on $X$. The basic sheaf $\vac$ is supported on the integral loops. A finite-dimensional representation $V$ of the dual group $\dualG$ gives a spherical Hecke kernel $T_V$. How much of the category of $G(\mathbb C[[t]])$-equivariant sheaves on $X(\mathbb C((t)))$ can one recover by applying those kernels to $\vac$?

The local conjecture of Ben-Zvi, Sakellaridis and Venkatesh predicts an equivalence with a category on a dual Hamiltonian space \cite[\S7.5]{BZSV}. Generation by the sheaves $F_V=T_V\star\vac$ is one part of this prediction. Gaitsgory and Nadler describe the tensor category generated through Hecke modifications of spherical quasimaps \cite{GN}. On the local quotient used here one must show that every orbit intersection complex actually occurs. We also ask whether its multiplicity in a specified perverse degree changes upon reduction modulo a prime.

Lin, Pham and Yu prove spherical generation for complex symmetric spaces $G/G^\theta$ under their Assumption~3.10. For a maximal $\theta$-split torus $S$ and their compatible maximal torus $T$, they assume that $Z_{G^\theta}(S)$ is connected and that the map of dominant cocharacters $X_*(T)^+\to X_*(S)^+$ is onto. They lift an orbit label to one dominant coweight and extract its intersection complex from the corresponding convolution. They identify the Satake span with the category of coherent $G(\mathbb C[[t]])$-equivariant $D$-modules on the loop space. Their coherence condition tests compactness after pullback to the loop space \cite[Definition~2.28, Remark~2.29, Proposition~3.25 and Theorem~3.26]{LPY}. In the overlapping symmetric cases this is the same generation question, in the respective sheaf conventions. Our argument uses two sufficiently deep modifications with a common orbit summand and does not require surjectivity of a map of dominant chambers. Lin, Pham and Yu also announce a companion on spherical and Iwahori generation by trace methods. Their public paper lists that work as in preparation \cite[\S1.3]{LPY}, \cite{LPYcomp}. The theorem over finite fields here concerns individual perverse multiplicities on one common good open. The public Theorem~3.26 does not state that comparison.

Write $I_a$ for the intermediate extension of the normalized constant line on the orbit with right valuation $a\in\valmon$. The small category $\Cb(X)$ consists of equivariant finite constructibles extended by zero from bounded pole stages and their finite stable extensions and retracts. For the large category we take its Ind-completion. Over the complex ground field our constructible category is Betti with complex coefficients.

\begin{theorem}\label{thm:introduction-betti}
Over $\mathbb C$, every $I_b$ occurs up to shift as a direct summand of a single $F_V$. The $F_V$ thickly generate $\Cb(X)$ and generate its Ind-completion under stable colimits.
\end{theorem}
This is Theorem~\ref{thm:betti}, proved in Section~\ref{sec:04-trace}. It gives an actual splitting after a shift. The shifts can vary with the orbit and the representation. The result allows both non-wavefront spaces and nonperverse vacuum translates.

For specialization, fix a model over an open subscheme of the ring of integers of a number field with the split reductive groups and smooth affine quotient above. Use characteristic-zero coefficients and choose the adapted torus quotient in the geometric generic fiber. In a geometric finite fiber take coefficients $\overline{\mathbb Q}_{\ell}$ for $\ell$ different from the residue characteristic. Use the same input-relative convention for the Hecke label on both fibers. With a chosen square root of the Tate twist, the notation $\langle j\rangle$ means the shift and half twist $[j](j/2)$. In the Weil assertion the split Satake kernels carry their balanced Weil structures and Frobenius fixes the external representation multiplicities.

\begin{theorem}\label{thm:introduction-uniform}
Let $H\subset G$ be a split integral model as above, with $X$ smooth affine and with spherical geometric generic fiber and connected open Borel stabilizer. Choose the adapted torus quotient in characteristic zero, after a finite number-field extension if necessary. There is a finite exceptional set of places of the original model, independent of $a,b,V,j,\ell$ and of the residue degree, with the following properties at every remaining geometric finite fiber and every invertible $\ell$.
\begin{enumerate}
\item For all $a,b\in\valmon$, all finite-dimensional $V$ and every $j\in\mathbb Z$, the multiplicity of $I_a$ in $\pH^j(T_V\star I_b)$ equals the corresponding Betti multiplicity.
\item Every orbit intersection complex is a shifted direct summand of a single vacuum translate. The vacuum translates thickly generate $\Cb(X)$ and generate its Ind-completion under stable colimits.
\item For split rational open Cartan data and compatible split maximal tori, the Weil multiplicity space with the balanced normalization is trivial. With the unbalanced degree-$j$ convention its geometric Frobenius is $q^{j/2}$ times the identity over a field of order $q$.
\end{enumerate}
\end{theorem}
This is Theorem~\ref{thm:uniform}, proved in Section~\ref{sec:07-multiplicities}. The exceptional places depend on the model. The proof chooses a finite extension that defines the torus and orbit data, spreads finitely many schemes, open maps and a volume, and removes the images of the excluded places together with the ramified places. Labels and kernels affect the size of the jet and Schubert tests only after this choice. The argument supplies no numerical prime bound for an unspecified model.

Two devices account for the strength of the statements. Start with an orbit sheaf whose membership in the generated category is unknown. A sufficiently deep modification of it and a modification of the basic arc contain shifts of the same orbit sheaf. An ordinary partial trace carries the projector onto that summand back to the original orbit sheaf. Over the fraction field of the degree-zero regular algebra the projector has positive finite rank. Its partial trace is the ratio of two positive ranks, giving a retraction without assuming that the original orbit already occurs.

Over a good arithmetic trait, a proper one-pole test and nearby cycles give an inequality for each label and perverse degree. Comparison of the vacuum endomorphism algebras fixes the total number of summands with multiplicity. All inequalities must therefore be equalities. Applying another Hecke kernel to a vacuum translate containing a given input orbit promotes the result to arbitrary orbit inputs. Keeping the Weil action throughout distinguishes a scalar Frobenius operator from a list of weights.

Sections~\ref{sec:02-notation}--\ref{sec:04-trace} treat the local geometry and partial trace. Sections~\ref{sec:05-specialization} and~\ref{sec:06-charts} compare the two fibers. Section~\ref{sec:06-weights} proves the scalar statement needed in Section~\ref{sec:07-multiplicities}. Section~\ref{sec:08-example} illustrates the distinction between generation and the first tensor degree in which an orbit occurs. The spectral moment algebra and the full categorical equivalence require additional input beyond these results.

\section*{Acknowledgements}
Pharos is an automated mathematical reasoning system built on Rethlas~\cite{Ju+26}. We thank Bin Dong, Guoxiong Gao, Jiedong Jiang, Shurui Liu, Zeming Sun, and Bin Wu for developing and refining Pharos. We also thank Jihao Liu, Bohan Fang, Jingjun Han, Guchuan Li, Ruochuan Liu, Yujie Luo, Zhenfu Wang, and Yijun Yuan for their feedback and suggestions on Pharos. Appendix~\ref{app:ai} documents the system's contribution. Responsibility for the mathematical statements and their proofs rests with the authors.

\section{The local categories and their normalizations}\label{sec:02-notation}
Let $k_0$ be an algebraically closed geometric ground field, $O=k_0[[t]]$ and $F=k_0((t))$.
Our complex data consist of a connected reductive group $G$, a closed connected reductive subgroup $H$ and the smooth affine right homogeneous space $X=H\backslash G$. A Borel subgroup $B$ of $G$ has an open orbit on $X$ with connected stabilizer. We use the ordinary cotangent polarization, an invariant volume and right translation. Write $J=G(O)$. For the Betti theorem the coefficient field is $k=\mathbb C$. Over the algebraic closure of a finite residue field we use $k=\overline{\mathbb Q}_{\ell}$ with $\ell$ invertible in the ground field. Coefficients for geometric comparison are identified in characteristic zero. We write $\dualG$ for the split Langlands dual over the coefficient field.

The small category $\Cb(X)$ is the idempotent-complete stable category of equivariant finite constructibles on $[X(F)/J]$ generated by closed pushforward from bounded pole stages. At a fixed stage finite constructibles descend to a finite jet model. We use extraordinary smooth inflation in the jet direction and cartesian descent for equivariance. Its large version is $\operatorname{Ind}(\Cb(X))$. The object $\vac$ is the extended dualizing complex of $X(O)$ with the invariant-volume dimension normalization. For a finite-dimensional algebraic representation $V$ of $\dualG$, write $T_V$ for its normalized perverse geometric Satake kernel and $F_V=T_V\star\vac$.

Choose an adapted torus $T\subset B$ and the torus quotient $T\to A_X$ of the open cell. Write $\valmon$ for the integral points of the right valuation cone in $X_*(A_X)$. Its label $a$ has representative $x_0t^a$ in the torus slice, where an integral lift to $T$ is understood. For $Hg$ in this orbit put $S_g=H(F)\cap gJg^{-1}$. For a sufficiently deep congruence subgroup $K\subset H(O)$ contained in $S_g$, set $d_g=\dim(H(O)/K)-\dim(S_g/K)$. The orbit perverse line is $\omega_{BS_g}\langle-d_g\rangle$ in extraordinary conventions. Its intermediate extension is $I_a$, with $I_0=\vac$. Here $\langle h\rangle=[h](h/2)$ over a finite field after fixing a square root of the Tate twist, and it is $[h]$ in Betti theory. We write $\pH^j$ for perverse cohomology in this normalization. A perverse constituent of $\pH^j$ appears as $I_a[-j]$ in a split complex. We index $T_V$ by the input-relative output modification. Reversing the frame inverts its relative coweight.

\section{Two modifications with a common orbit summand}\label{sec:03-modifications}

We work over $\mathbb C$ with the right action and the perverse normalization
of Section~\ref{sec:02-notation}. Put $Y=[X(F)/J]$, write
$\OO_a=x_0t^aJ$ and let $Y_a=[\OO_a/J]$. On each pole stage we identify
the orbit coefficients and their intermediate extensions. We then find
a dense output orbit common to two modifications and detect its
intersection complex using bundles on $\mathbb P^1$.

\begin{theorem}[Geometric Satake]\label{thm:satake}
The normalized spherical kernels carry the rigid tensor action of $\Rep(\dualG)$, with the ordinary pivotal identification $V\simeq V^{\vee\vee}$.
\end{theorem}

In the affine Grassmannian $\Gr_G=G(F)/J$, write
$\overline{\Gr}_\nu=\overline{Jt^\nu J/J}$ for $\nu\in X_*(T)$.
In the Satake labelling, $\IC_{\overline{\Gr}_\nu}$ corresponds to the irreducible
module of highest weight the dominant representative of $\nu$.
We use the tensor structure with the ordinary symmetry on the
representation fiber functor \cite[Theorems~5.2.9 and~5.3.2]{Zhu}.
If the input and output lattices in a common punctured frame are $g_iJ$
and $g_oJ$, the input-relative output position is $Jg_i^{-1}g_oJ$.
Thus an output-frame description of the same correspondence uses $\overline{\Gr}_{-\nu}$
when the input-frame bound is $\overline{\Gr}_\nu$. On highest weights this is the
contragredient involution.

A placid presentation is, étale locally, an inverse limit of finite-type
schemes with smooth affine transitions. We use ind-placid presentations
obtained by taking unions along finitely presented closed embeddings.

\begin{theorem}\label{thm:cartan-inputs}
For a smooth affine spherical homogeneous space in characteristic zero, the Cartan parametrization identifies arc-group orbits with integral valuations in the valuation cone. The linear pole stages admit placid presentations, and the orbit and orbit-closure inclusions on reduced supports are finitely presented on these windows. For a nonzero primitive valuation the elementary toroidal embedding defines a spherical stabilizer of a nonzero normal vector on its boundary divisor. This group has the dimension and the Borel eigencharacter lattice of the original spherical subgroup.
\end{theorem}

In the finite-jet presentation of an orbit one uses the images of its
loop stabilizer.
The Cartan representatives and their orbit schemes are described in
\cite[Theorem~2.3.5, Proposition~2.3.7 and Lemma~2.3.10]{SW}.
The finite-presentation assertions extend to spherical orbit closures
by \cite[Theorems~35--36 and Remark~37]{CY}. The normal stabilizer and
its weight lattice are described in \cite[Definition~2.3 and
Proposition~2.4(1)]{BM}.

\begin{theorem}\label{thm:gluing-inputs}
Bundles on a curve glue from the complement of a point and its formal disk with a punctured-disk identification. The affine Grassmannian classifies the resulting framed modifications. A bundle for a connected semisimple group on a curve admits a trivialization away from one point locally on the base in the uniformization topology. For Cartesian constructibles on placid quotients the usual restriction tests glue perverse structures on a finite placid stratification; proper base change and smooth descent agree with their finite-presentation versions on admissible charts.
\end{theorem}

We use disk gluing on families and one-point uniformization in
\cite[Theorems~1.4.2--1.4.3, Corollary~1.4.5 and Theorem~4.1.6]{Zhu}.
Punctured frames for connected reductive groups exist $h$-locally on the base
\cite[Proposition~8.1(2) and Remark~8.2]{CN}. For the constructible
categories the quotient gluing, product exchange and perverse stratum
tests are given in \cite[Proposition~5.5.7, Lemma~5.5.8,
Proposition~6.4.2 and Corollary~6.4.9]{BKV} and in the Betti
formulation of \cite[Lemmas~8.6--8.7 and Proposition~8.12]{CN}.

\begin{theorem}\label{thm:projective-splitting}
For a projective map of finite-type complex varieties the direct image of a constant-coefficient intersection complex satisfies relative hard Lefschetz and has semisimple perverse cohomology. For a projective map over a finite field the corresponding assertions for a pure perverse input give geometric semisimplicity and relative hard Lefschetz. In a bounded category with a $t$-structure a Lefschetz operator satisfying the Lefschetz isomorphisms gives a direct sum of the shifted cohomology objects, with the Tate twists in the Weil setting.
\end{theorem}

The complex projective assertion is \cite[Theorem~2.1.2 and
Corollary~2.2.1]{deC}. Purity gives its geometric finite-field version
\cite[5.3.8, 5.4.5 and 5.4.10]{BBD}. The splitting uses a degree-two
operator on the object in its own category \cite[\S\S2.1--2.2]{dCM}.
The version with a twist is \cite[Theorem~1]{VdB}.

\begin{lemma}\label{lem:modifications-restriction}
Let an ind-placid group $L$ act on an ind-placid space $A$. For an
$L$-invariant topologically finitely presented locally closed inclusion
$i_A:D\hookrightarrow A$, let $i_L:[D/L]\hookrightarrow[A/L]$ be the
quotient inclusion. Write $\pi_D,\pi_A$ for the two quotient atlases.
Then $\pi_D^!i_L^*\simeq i_A^*\pi_A^!$ on complexes given by
cartesian constructible descent data on the action nerve.
\end{lemma}

\begin{proof}
On the action nerve the inclusion in degree $s$ is
$L^s\times D\hookrightarrow L^s\times A$. For a product projection at
finite type, extraordinary pullback is exterior product with the
dualizing complex of the other factor, so it commutes with ordinary
restriction in the first factor. On a placid scheme chart the inclusion
and a finite coefficient descend to a common smooth presentation level.
The product identity commutes with smooth inflation and with colimits
on the scheme chart. On ind-placid factors use closed pushforward from
the bounds, which commutes with restriction by proper base change.
The action and multiplication maps reduce to projections by the
isomorphisms $(l,z)\mapsto(l,lz)$ and $(l,l')\mapsto(l,ll')$.
Thus the levelwise ordinary restrictions are compatible with the
extraordinary descent maps. They give the left adjoint to locally
closed direct image under the gluing of Theorem~\ref{thm:gluing-inputs}.
Evaluation in degree zero gives the asserted exchange.
\end{proof}

\begin{lemma}\label{lem:modifications-finite-recollement}
Let $E\subset Y$ be a locally closed union of finitely many orbits on a
pole stage. Let $i:D\hookrightarrow E$ be a closed union of its orbits
and $j:U\hookrightarrow E$ the open complement. Then $i_*,i^*,i^!$,
$j_*$ and $j^*=j^!$ preserve bounded finite equivariant constructibles.
The perverse structure for the orbit stratification restricts to a
bounded $t$-structure on the finite equivariant constructibles on $E$.
\end{lemma}

\begin{proof}
We descend the open and closed inclusions to finite levels, then form
perverse truncations by removing one closed orbit at a time.

\emph{Restriction and direct image.}
By Theorem~\ref{thm:cartan-inputs} the orbit and orbit-closure
inclusions on a placid chart descend on reduced supports to a common
finite level. Products of the finitely many closure ideals define the
closed unions there. Thus $i$, $j$ and a given finite coefficient can
be read at a common level on a scheme atlas. The constructible
operations there preserve bounded constructibility. They commute with
extraordinary smooth inflation by smooth base change for $j_*$ and
$i^*$, proper base change for $i_*$, and composition for $i^!$ and
$j^!$. On the quotient, Lemma~\ref{lem:modifications-restriction}
identifies ordinary restriction with this chart calculation. For
$j_*$, smooth base change along the jet projections makes the chart
direct images cartesian on the action nerve. They give the right
adjoint to $j^!$ on descent data.

\emph{Perverse truncation.}
For the orbit of $Hg$, conjugation by $g$ identifies its stabilizer
in $J$ with $S_g$. A finite coefficient on $BS_g$ descends to a
finite jet model. In dualizing normalization its perverse truncation
is ordinary coefficient truncation with the fixed stratum shift. This truncation
preserves cartesian descent on the smooth nerve of the point atlas and
gives a bounded $t$-structure on finite stratum objects.
For the induction take $D$ to be a single closed orbit. Given a finite
object $L$ on $E$ and $m\in\mathbb Z$, form the successive fibers
\[
\begin{aligned}
 L'  &= \operatorname{fib}\bigl(L\longrightarrow j_*\,{}^p\!\tau_{>m}j^*L\bigr),\\
 L'' &= \operatorname{fib}\bigl(L'\longrightarrow i_*\,{}^p\!\tau_{>m}i^*L'\bigr).
\end{aligned}
\]
Both are finite by induction and the chart calculation. The open
restriction of $L''$ is \({}^p\!\tau_{\le m}j^*L\) and its ordinary
closed restriction is \({}^p\!\tau_{\le m}i^*L'\). The cone of
$L''\to L$ is an extension of $j_*\,{}^p\!\tau_{>m}j^*L$ by
$i_*\,{}^p\!\tau_{>m}i^*L'$. Both terms are in perverse degrees $>m$,
since $i_*$ is $t$-exact and $i^!j_*=0$. The glued bounds of
Theorem~\ref{thm:gluing-inputs} thus identify $L''$ and this cone with
the two truncations of $L$. The ordinary and extraordinary
restrictions of $L$ have bounded amplitude on each orbit. There are
finitely many orbits, so the same tests bound its perverse amplitude
on $E$.
\end{proof}

\begin{proposition}\label{prop:bounded-strata}
Over $\mathbb C$ each pole stage has finitely many $J$-orbits, and every algebraic jet image of the stabilizer of an actual loop is connected. Finite equivariant perverse coefficients on a stratum are sums of its normalized constant line. On any closed bounded union of orbits its orbit intersection complexes thickly generate the bounded equivariant constructible category.
\end{proposition}

\begin{proof}
We count the orbits in an affine embedding, identify their coefficient
systems by evaluation, and construct the intermediate extensions and the
recollement triangles on each bound.

\emph{Finiteness of the pole stage.}
Choose a closed equivariant embedding of $X$ in a representation by
taking a finite-dimensional $G$-stable space of algebra generators
in $\mathbb C[X]$. On the slice $x_0T$, each nonzero weight component of
$x_0$ is multiplied by a character $\chi$ of $A_X$. The pole bound $n$
is therefore given on the slice by $\langle\chi,a\rangle\ge -n$ for
this finite list of characters. The stage is $J$-stable, and
Theorem~\ref{thm:cartan-inputs} gives one slice representative in each
orbit. An unbounded intersection of these half-spaces with the rational
polyhedral valuation cone would have a nonzero integral recession
vector $v$. All the coordinates of $x_0t^v$ would be integral.
Closedness of $X$ puts this point in $X(O)$. Smooth lifting for
$G\to X$ gives $X(O)=\OO_0$, contradicting the distinct Cartan
labels $0$ and $v$. Thus the
intersection is bounded and has finitely many lattice points. Each orbit
closure lies in the closed pole stage of its representative.

\emph{The stabilizer and its coefficients.}
The weight lattice of the open Borel orbit is the annihilator of the
image of $B_{x_0}$ in $B/R_uB$. It is saturated since $B_{x_0}$ is
connected. For any spherical subgroup with this same lattice the general
Borel stabilizer has connected torus image, by the character group
description of subgroups of a torus. Its kernel in $R_uB$ is connected
in characteristic zero. To see that the spherical subgroup itself is
connected, consider its action on $G/B$. Its identity component has an
open orbit by dimensions. Every component preserves this unique open
orbit and hence meets the stabilizer of a general flag. The latter is
the connected stabilizer just computed.

The stabilizer in $J$ of $Hg$ is $g^{-1}S_g g$. For $a\ne0$, write
$a=m_a a_0$ with $a_0$ primitive and $m_a\in\mathbb Z_{>0}$. In toric
coordinates for the ray of $a_0$, the arc is $(t^{m_a},1,\ldots,1)$, so it
meets the same closed divisor as the primitive arc. Denote its limit
by $y$ and the stabilizer of a nonzero normal vector by $H(a)$.
The preceding argument and
Theorem~\ref{thm:cartan-inputs} give connectedness of $H(a)$.
Let $z$ be a local equation of the closed orbit divisor at $y$. An
element $\gamma\in J$ fixing the arc has $\gamma(0)$ fixing $y$. Near
$(y,\gamma(0))$ the two equations $z(x'\gamma')$ and $z(x')$ of the
invariant divisor differ by a unit. On the arc, $z$ is nonzero in $F$,
so cancellation shows that the unit reduces to $1$ at $(y,\gamma(0))$.
Thus evaluation lies in $H(a)$.

The schematic closure of the generic stabilizer in $G_O$ is a flat
finite-type group scheme over $O$. Its fibers are smooth in
characteristic zero, so it is smooth and its special fiber has dimension
$\dim H$ by smoothness along the identity. Its $O$-points are precisely
the stabilizer of the arc, and every point of its special fiber lifts by
smoothness and completeness. The evaluation image is consequently a
closed subgroup of $H(a)$ of full dimension and equals $H(a)$. For an
integral representative at $x_0$, evaluation gives its connected
stabilizer conjugate to $H$. Write $J_n=G(O/(t^n))$ and let $A_n$ be
the algebraic image of $g^{-1}S_g g$ in $J_n$. Changing the slice
representative by $J$ conjugates the stabilizer and its images. Each $A_n$ maps onto
the evaluation image with kernel a subgroup of a unipotent congruence
group, hence connected. The stabilizer is the inverse limit of the
$A_n$ with surjective transitions, so it is connected and has
pro-unipotent kernel over the evaluation image. The orbit has jet
presentation $\varprojlim_n (A_n\backslash J_n)$. Indeed, representatives
of compatible cosets lift compatibly, locally in the faithfully flat
topology, since $A_{n+1}\to A_n$ is surjective. Its quotient by $J$ is
$BS_g$. On $BS_g$ a finite local system is determined at the point
atlas by a representation of the component group. Thus finite local
systems are constant. The dualizing line is finite since on a placid
scheme chart it is inflated from the dualizing complex of a finite
level. Ordinary truncations generate finite stratum objects from this
line, and the perverse normalization puts it in shift $[-d_g]$.

\emph{Finite intermediate extensions.}
Start with the perverse line on $Y_a$. In $\overline{Y_a}$ adjoin one
boundary orbit at a time, adding it as a closed stratum $i$ in the new
open union and denoting the previous open by $j$. Suppose its finite
perverse middle extension on the previous open is $P$. Put
$C_P=i^*j_*P$, and let $C_P^{\ge0}$ be its truncation in degrees at least
zero for the perverse structure on this single stratum. By
Lemma~\ref{lem:modifications-finite-recollement} all these operations
preserve finiteness. Form the fiber of the natural map
\[
                   j_*P\longrightarrow i_*C_P^{\ge0}.
\]
This finite object restricts to $P$ on the open, to
\({}^p\!\tau_{\le-1}C_P\) by $i^*$, and to $C_P^{\ge0}[-1]$ by
$i^!$, since $i^!j_*P=0$. These are the two strict boundary bounds for
the middle extension. The bounds on the previously adjoined strata
persist on their open neighborhood. Induction gives the finite object
$I_a$ on its entire closure.

\emph{Generation on the bound.}
For a finite $L$, the closed term in the triangle
$i_*i^!L\to L\to j_*j^!L$ is finite by
Lemma~\ref{lem:modifications-finite-recollement}.
On $\overline{Y_a}$ apply the triangle to $I_a$. Once finite objects
on its boundary have been generated, the triangle gives the costandard
extension of its open line. This gives the costandard extensions of all
finite stratum objects by truncation. Their direct images in a larger
closed union factor through the same orbit closures. Removing the
maximal open orbits of that union and applying the triangle to an
arbitrary finite object completes the induction.
\end{proof}

\begin{lemma}\label{lem:modifications-common-image}
Let $H\subset G$ be connected complex reductive groups, with
$X=H\backslash G$ smooth affine and $B_{x_0}$ connected on the open
orbit $x_0B$. Let $x\in X(F)$ and let $q:X_*(T)\to X_*(A_X)$ be the
map of the adapted torus. Then there exist integral antidominant
cocharacters $\lambda,\mu$ such that the Schubert modifications of
$\overline{xJ}$ by $\overline{\Gr}_\lambda$ and of
$X(O)$ by $\overline{\Gr}_\mu$ both have reduced image $\overline{x_0t^\mu J}$.
The orbit $x_0t^\mu J$ has valuation $q(\mu)$.
\end{lemma}

\begin{proof}
We bound the unipotent coordinates of a generic point of $xJ$, then
compute the image in the two input frames.

\emph{A uniform bound on a cylinder.}
The orbit map $B\to x_0B$ has a rational section. Its generic fiber is a
torsor for the connected solvable group $B_{x_0}$. Its torus quotient is
split, and its unipotent radical has a filtration with additive quotients.
A torsor for a split torus over a field has a point by choosing a basis
in each associated line. An additive torsor in characteristic zero has
a rational point by averaging the conjugates of a point over a finite
Galois extension. Successive lifting supplies the rational section.
Fix ordered root coordinates on $R_uB$.
On a dense open cylinder in $J$ the section gives
\[
 xj=x_0d(j)u(j),\qquad d(j)\in t^mT(O),\qquad u(j)\in R_uB(F)
\]
for one $m\in X_*(T)$, with a common lower bound on the orders of the
root coordinates of $u(j)$. Indeed, $G_F\to X_F$, $g\mapsto xg$, is
dominant. On a big cell of $G$, the numerators and denominators for
the finitely many coordinates of the section are polynomials in the
cell variables over $F$, after clearing torus denominators. For each
nonzero polynomial, divide out its lowest coefficient power of $t$.
Its reduction is a nonzero polynomial. Requiring all these reductions
to be nonzero on $j(0)$ fixes the orders of all the rational functions.
These conditions define a dense cylinder since the jets of the connected
group $G$ are irreducible. Identically zero root coordinates impose no
condition.

\emph{The dense outputs.}
Take $\lambda$ sufficiently far in the strictly antidominant chamber that
$\mu=m+\lambda$ is strictly antidominant and
$t^{-\lambda}u(j)t^\lambda\in J$ on the cylinder. Indeed, conjugation
multiplies the $\alpha$-coordinate by $t^{-\langle\alpha,\lambda\rangle}$
for each positive root $\alpha$. Large multiples of an integral interior
cocharacter suffice. For a torus there are no root inequalities. We get
\[
                xjt^\lambda J=x_0t^{m+\lambda}J .
\]
For the basic input, on the dense open where $x_0j(0)\in x_0B$, smooth lifting for
$B\to x_0B$ gives $x_0j\in x_0 B(O)$. Since
$t^{-\mu}B(O)t^\mu\subset J$, this gives $x_0jt^\mu J=x_0t^\mu J$.

In either incidence the open input orbit and the open Schubert cell
are dense in the twisted product of their closures, as one sees in an
input frame. With a free output frame the points on their product have
outputs $xj_1t^\lambda j_2$, or $x_0j_1t^\mu j_2$, with $j_1,j_2\in J$.
The cylinders just found give dense subsets of these products. The
output map is proper. In an output frame its source is the closed
condition that the inverse modification lie in the input support, inside
the product with the projective inverse Schubert bound. All loops here
have bounded poles since the matrices of a bounded modification and its
inverse have bounded denominators. Hence the reduced images are the
asserted orbit closure.

To read its valuation, take a rational eigenfunction with
$f_\chi(yb')=\chi(b')f_\chi(y)$ for $b'\in B$. It is regular and
invertible on $x_0B$. Write a general constant element of $G$ as
$u^-b'$ in the opposite big cell. Then
$t^\mu u^-t^{-\mu}$ specializes to the identity, so
\[
 \operatorname{ord}_t f_\chi(x_0t^\mu u^-b')=\langle\chi,\mu\rangle .
\]
Generic translates compute the invariant valuation. This gives $q(\mu)$
on the weight lattice, also in the torus case.
\end{proof}

The cocharacter $\mu=m+\lambda$ depends on the input and the chosen
depth. Integral surjectivity of the antidominant chamber would say that
every prescribed valuation is a chamber image from the basic input.

\begin{construction}\label{constr:modifications-one-pole}
Take $C=\mathbb P^1$, $p=0$, $C^\circ=C-\{p\}$, and use $t$ as disk
coordinate at $p$. Let $Z$ classify a $G$-bundle on $C$ equipped with
an $H$-reduction on $C^\circ$. Restriction defines $r:Z\to Y$, using
inversion from the left fiber $G/H$ to $X$. Thus a lattice $gJ$ in a
punctured $H$-frame gives the right loop $Hg$ in its disk frame. Write
$\mathcal P$ for the space of $H$-bundles on $C$ framed on the disk.
By Theorem~\ref{thm:gluing-inputs}, punctured $H$-frames and gluing give the presentations
\[
 Y=[H(F)\backslash\Gr_G],\qquad
 Z=[H(F)\backslash(\Gr_G\times\mathcal P)] .
\]
Indeed, the lattice extends the induced $G$-bundle across $p$, and the
remaining datum is the outside $H$-bundle with its punctured frame.
Gluing to the trivial bundle on the disk identifies this datum with
$\mathcal P$. Forgetting it gives $r$.

For a closed bounded union $E\subset Y$ choose one lift of each of its
finitely many orbits by Proposition~\ref{prop:bounded-strata}, using its
lattice and the trivial framed $H$-bundle. Take a
quasicompact open $\mathcal B\subset\Bun_G(C)$ containing the resulting
$G$-bundles and put $\Omega=r^{-1}E\times_{\Bun_G(C)}\mathcal B$.
This is a finite-type algebraic stack. Indeed a pole bound $n$ in the
affine embedding writes a quasimap over a family of bundles as a section
of the associated vector bundle twisted by $np$. Locally on a finite-type
base these sections form the kernel of a differential between two vector
bundles computing curve cohomology. Clearing the poles of the defining
equations of $X$ gives closed conditions there. The further support
condition $E$ is closed. The opens obtained by enlarging $\mathcal B$
cover $r^{-1}E$. The bundle bound matters already at $Y_0$, whose full
inverse image is $\Bun_H(C)$. For $H=\mathrm{SL}_2$ this includes the
bundles $\OO_C(d)\oplus\OO_C(-d)$ for every integer $d\ge0$.

Over a fixed Schubert bound in the lattice atlas, the framed $H$-bundles
occurring above $\Omega$ also form a bounded family after forgetting
the frame. Their induced $G$-bundles are inverse bounded modifications
of bundles in $\mathcal B$. They lie in a quasicompact bundle open since
the bounded Hecke correspondence over $\mathcal B$ is of finite type.
Global $H$-reductions over that open form a finite-type stack by the
same section argument with pole bound zero. On this bounded part we
may therefore use finite-type jet-frame stacks over a bounded open
of $\Bun_H(C)$. The order of frame needed to specify the modification
is finite since a sufficiently deep congruence fixes the finite lattice
quotient containing the given Schubert bound.
\end{construction}

\begin{lemma}\label{lem:modifications-one-pole-test}
Over $\mathbb C$, let $r_\Omega:\Omega\to E$ be the restriction of $r$
in Construction~\ref{constr:modifications-one-pole}. The functor
$R_\Omega L=(r_\Omega^!L)[\dim H]$ takes bounded finite equivariant
constructibles on $E$ to bounded cartesian constructibles on $\Omega$.
\begin{enumerate}[label=(\roman*)]
\item On bounded finite equivariant constructibles it detects
isomorphisms and preserves and reflects both perverse bounds.
\item For $Y_a\subset E$, it carries $I_a$ to the middle extension
of the perverse constant lines on the components of $\Omega\cap r^{-1}Y_a$.
\end{enumerate}
\end{lemma}

\begin{proof}
We compute the shift on each orbit and then compare ordinary and
extraordinary restrictions along its boundary.

\emph{The shift on an orbit.}
Write $S'=S_g\cap H(O)$ for $Hg\in\OO_a$. The single-orbit stack above
$BS_g$ is $[\mathcal P/S_g]$. Its common cover $[\mathcal P/S']$ with
$\Bun_H(C)=[\mathcal P/H(O)]$ has smooth fibers $S_g/S'$ and $H(O)/S'$,
respectively. Both are finite-dimensional homogeneous spaces. Indeed a
sufficiently deep congruence in $H(O)$ lies in $S'$, and, bounding the
entries of $g$ and $g^{-1}$ in a faithful representation, we also have
$S_g\cap g\ker(J\to G(O/t^n))g^{-1}\subset S'$ for $n$ large. These
give the two homogeneous spaces at finite jet levels. The deformation
complex of an $H$-bundle $P$ on $C$ is $R\Gamma(C,\operatorname{ad}P)[1]$.
There is no obstruction in degree two, and $\operatorname{ad}P$ has degree
zero because the adjoint determinant is trivial. For a vector bundle of
rank $s$ and degree zero on $C$, a rational frame gives an inclusion
of $\OO_C(-m)^s$ with torsion quotient of length $ms$ for $m$ large.
Its Euler characteristic is therefore $s(1-m)+ms=s$. This gives
$\dim\Bun_H(C)=-\dim H$. Consequently $r^{-1}Y_a$ is smooth, with
\[
 \dim r^{-1}Y_a
 =-\dim H+\dim H(O)/S'-\dim S_g/S'=d_g-\dim H .
\]
The last difference is unchanged on replacing $S'$ in both denominators
by the common congruence subgroup defining $d_g$. Extraordinary pullback
takes dualizing complexes to dualizing complexes. Thus $R_\Omega$ sends
the orbit line to $\omega_{r^{-1}Y_a}[-\dim r^{-1}Y_a]|_\Omega$, the
ordinary perverse constant line. On $BS_g$ a bounded finite complex
has a finite perverse truncation tower by
Lemma~\ref{lem:modifications-finite-recollement}. Its perverse
cohomology objects are sums of the orbit line by
Proposition~\ref{prop:bounded-strata}. Shifted pullback takes them to
perverse constant sheaves of the same ranks on $\Omega\cap r^{-1}Y_a$.
Thus the pulled-back truncation triangles give a filtration whose
successive pieces are perverse sheaves in their original degrees.
These are its perverse cohomology sheaves, and the stratum is nonempty,
so their ranks detect both bounds.

\emph{Exchange at the boundary.}
Trivializing the outside $H$-bundle gives
$Z=[H(\mathbb C[t^{-1}])\backslash\Gr_G]$ in the constructible descent
topology. To obtain this trivialization in families, first frame the
puncture locally and extend the bundle to $C$. The quotient by
$H_{\rm der}$ is a split torus bundle. Each associated line on $C$
is locally a line from the base tensored with $\OO_C(d)$, where
$d\in\mathbb Z$ is its fiber degree. This follows by twisting to fiber
degree zero and evaluating sections. On $C^\circ$ a
torus frame therefore reduces the bundle to $H_{\rm der}$. Frame its
puncture locally, extend it across $p$, and apply semisimple
uniformization in Theorem~\ref{thm:gluing-inputs}.
The changes of the resulting outside frame are exactly the polynomial
loops in $t^{-1}$.

For a locally closed union $i:D\hookrightarrow E$, both quotients now
have the same atlas $A=E\times_Y\Gr_G$ and the same inverse image
$A_D$. On each finite Schubert bound the pole equations are finite,
and each of the resulting closed bounds is of finite type. Thus $A$
and its locally closed pieces are ind-placid. The action groups $H(F)$ and
$H(\mathbb C[t^{-1}])$ are ind-placid, the first by the smooth affine
pole-stage presentation and the second by its closed polynomial degree
bounds. Write $i_Z:r^{-1}D\hookrightarrow r^{-1}E$ for the inverse
image inclusion and $r_D:r^{-1}D\to D$ for the restriction of $r$.
Consider the exchange map
\[
             i_Z^* r^! \longrightarrow r_D^! i^* .
\]
For $i_A:A_D\hookrightarrow A$ and the atlas $\pi:A\to E$,
Lemma~\ref{lem:modifications-restriction} applied to both actions
identifies the pullback of this map to $A_D$ with the identity of
$i_A^*\pi^!$, since the two maps from $A$ to $E$ agree. Cartesian
descent for the polynomial loop action gives the isomorphism.
Extraordinary restriction commutes by composition, and closed
pushforward commutes by proper base change. All three identifications
persist on $\Omega$.

For a finite object $L$ on $E$, both restrictions to every orbit are
finite by Lemma~\ref{lem:modifications-finite-recollement}, applied
to the orbit closure and its open orbit. The exchanges and
the stratum calculation give bounded constructible restrictions on
$\Omega$. The open--closed triangles over this finite stratification
give bounded constructibility on $\Omega$ itself. The ordinary
upper and extraordinary lower stratum tests now give the equivalence
of perverse bounds. If the pullback vanishes, all extraordinary
orbit restrictions of the finite object vanish. Successively removing
a closed orbit in the triangle $i_*i^!L\to L\to j_*j^*L$ gives $L=0$.
Applying this argument to the finite cone of a morphism detects
isomorphisms. For $I_a$, the strict upper and lower boundary bounds
pass through the same exchanges. Together with the open perverse
lines they characterize the stated middle extension.
\end{proof}

\begin{lemma}\label{lem:modifications-leading-summand}
Over $\mathbb C$, let $a,c\in\valmon$ and
let an irreducible $\dualG$-module $V$ have input-relative Schubert
bound $\overline{\Gr}_\nu$. Suppose the reduced image of the modification of
$\overline{\OO_a}$ is $\overline{\OO_c}$. Then $T_V\star I_a$ contains
a shifted copy of $I_c$.
\end{lemma}

\begin{proof}
We prove finiteness on the local incidence and identify its direct
image on a projective one-pole chart. A local ample class then splits
the perverse degrees, and a boundary projector isolates the dense
orbit in one of those degrees.

\emph{Finiteness of the local convolution.}
Put $M=T_V\star I_a$ and $E=\overline{Y_c}$. In an output frame the
support incidence is closed in the product of the output pole chart
with $\overline{\Gr}_{-\nu}$. It imposes the condition that the input
lie in $\overline{\OO_a}$. By Theorem~\ref{thm:cartan-inputs} this
condition is given on a bounded pole stage by equations at finite
level on reduced supports. On a fixed Schubert bound both changes of
frame have bounded denominators, so a finite input jet in these
equations uses only finitely many output and frame coefficients.
Thus the incidence descends on each output chart to a closed
subscheme of a product with the projective Schubert bound.
In an input frame its coefficient is the exterior product of the
finite object $I_a$ of Proposition~\ref{prop:bounded-strata} and
$\IC_{\overline{\Gr}_\nu}$. Choose a jet order defining $I_a$ and
through which the frame action on the Schubert bound factors.
The same denominator bound gives a finite output jet order for these
input data. Cartesian descent on the jet-frame torsor then gives the
coefficient on the finite-level incidence. Its proper direct image
is bounded constructible. Proper base change in Theorem~\ref{thm:gluing-inputs}
identifies its smooth inflation with the pullback of $M$ to the
output chart. With its $J$-equivariance this makes $M$ a bounded
finite constructible on $E$.

\emph{The projective map and its coefficient.}
In Construction~\ref{constr:modifications-one-pole}
the modification changes only the disk lattice and keeps the same
framed outside bundle. The global correspondence is therefore the base
change over the output of the local one. The same product with
$\mathcal P$ describes the input square. In an input disk frame the
coefficient is the twisted exterior product of the input sheaf and
$\IC_{\overline{\Gr}_\nu}$. Pulling back affects only the input factor, and the
normalization $[\dim H]$ occurs there once. Proper base change gives
$R_\Omega M$ as the full global direct image over $\Omega$.

Choose a smooth surjective atlas $u:Q\to\Omega$ with $Q$ a finite
disjoint union of affine schemes. Write $e$ for its relative dimension
on the piece under consideration. On bounded cartesian constructibles
on $\Omega$, smooth descent makes $u^*[e]$ perverse exact and
conservative. By Lemma~\ref{lem:modifications-one-pole-test},
on the input each component carries the middle extension of its
constant line. This holds on all input opens by enlarging their bundle
bounds. In a disk frame its product with the Schubert IC is the
IC of the product closure. Over the open product the coefficient is
constant, and the strict boundary bounds descend through the smooth
frame torsors. For the Schubert factor one can use frames of finite
order, since its action factors through a finite jet group. The output
bundle open cuts out an open in this supported incidence, and base
change by $u$ is smooth on the source. Hence on $Q$ the source
coefficient is a finite sum of constant-coefficient ICs. The preimage
includes the entire projective fiber at each tested output.

In the output frame, embed the inverse Schubert bound in a finite
Grassmannian using a faithful representation of $G$ and the quotient
of two fixed lattice bounds. The lattice map is a monomorphism since
$G$ is closed in the general linear group, and is proper on the Schubert
bound, hence is a closed immersion there. The Plücker line is
$J$-linearized since $J$ preserves the reference lattice and its bounds.
It gives a relatively ample line on the local incidence by restriction
and descent. In particular the morphism above $Q$ is projective.
The linearization comes from the action of a finite jet group on the
lattice quotient. Cup product with the first Chern class on the
finite-level incidence followed by proper pushforward gives
$\eta:M\to M[2]$ in the finite equivariant
category. Its pullback is the operator of the same ample line on $Q$.

\emph{Splitting the perverse degrees.}
By Lemma~\ref{lem:modifications-finite-recollement} the objects
$P_j=\pH^j M$ are finite, and only finitely many are nonzero.
Perverse exactness identifies $u^*[e]R_\Omega P_j$ with the $j$-th
perverse cohomology of the projective direct image on $Q$.
Theorem~\ref{thm:projective-splitting} applied to the source ICs makes
this sheaf semisimple. For every $m\ge0$ it also makes the pullback
of $\eta^m:P_{-m}\to P_m$ an isomorphism. Its cone is finite and has
zero pullback to $Q$, so Lemma~\ref{lem:modifications-one-pole-test}
and smooth descent give zero cone on $E$. The splitting criterion of
Theorem~\ref{thm:projective-splitting} now applies to the local
operator $\eta$ in the finite equivariant category on $E$ with its
bounded perverse $t$-structure. It gives $M\simeq\bigoplus_j P_j[-j]$
there.

\emph{The dense orbit contributes.}
In $Q$, choose a point over $Y_c$. A local modifying lattice lifts
with the given outside bundle, so the fiber meets the support of a
source IC. Let $D_s$ be the dimension of such a source component. Its
bottom ordinary cohomology sheaf is the direct image of the constant
sheaf from its smooth dense locus, in degree $-D_s$. Indeed successive
middle-extension truncations preserve that bottom degree. The constant
section $1$ has nonzero germ at every point of the component and gives
a nonzero section on the fiber. In bottom degree this section survives
to hypercohomology, so proper base change gives a nonzero stalk in
degree $-D_s$. The open stratum on $Q$ has dimension
$D_o=d_{g_o}-\dim H+e$ for $Hg_o\in\OO_c$. By the stratum test in
Lemma~\ref{lem:modifications-one-pole-test}, $P_j|_{Y_c}$ is nonzero
for $j=D_o-D_s$. In the input frame
$D_s=d_{g_i}-\dim H+\dim \overline{\Gr}_\nu+e$, with $Hg_i\in\OO_a$.

Let $i:E-Y_c\hookrightarrow E$ be the closed boundary. In the local
perverse heart the maps
\[
 A=\pH^0(i_*i^!P_j)\xrightarrow{\alpha}P_j
       \xrightarrow{\beta} B'=\pH^0(i_*i^*P_j)
\]
give the largest boundary subobject and quotient, by adjunction.
Lemma~\ref{lem:modifications-finite-recollement} makes $A$ and $B'$
finite. The restriction exchanges and perverse exactness identify
the pulled-back maps with the boundary maps on $Q$. For a semisimple
perverse sheaf their composite identifies the two copies of the sum
of its boundary summands. Hence the finite cone of $\beta\alpha$
vanishes on $Q$. Lemma~\ref{lem:modifications-one-pole-test} gives
invertibility on $E$. The complementary local projector
$1-\alpha(\beta\alpha)^{-1}\beta$ has image with no boundary subobject
or quotient. Its image is the intermediate extension of $P_j|_{Y_c}$.
Proposition~\ref{prop:bounded-strata} identifies this nonzero
coefficient with a finite sum of the orbit line. Splitting $P_j[-j]$
in $M$ gives a copy of $I_c[-j]$ as claimed.
\end{proof}

\begin{proposition}\label{prop:common}
Over $\mathbb C$, for each $b\in\valmon$ there are $c\in\valmon$, finite-dimensional $\dualG$-modules $W,U$ and integers $h,h'$ such that $I_c[h]$ is a direct summand of $T_W\star I_b$ and $I_c[h']$ is a direct summand of $F_U$.
\end{proposition}

\begin{proof}
Apply Lemma~\ref{lem:modifications-common-image} to $x=x_0t^b$ and put
$c=q(\mu)$. Choose $W,U$ corresponding by Theorem~\ref{thm:satake} to
$\overline{\Gr}_\lambda,\overline{\Gr}_\mu$, respectively, in the input frame.
Lemma~\ref{lem:modifications-leading-summand} for the input $I_b$ gives
the first summand, and its application to $I_0=\vac$ gives the second.
For $Hg_b\in\OO_b$ and $Hg_c\in\OO_c$, the bottom cohomology tests in
that lemma give the respective shifts
\[
 h=d_{g_b}+\dim \overline{\Gr}_\lambda-d_{g_c},\qquad
 h'=\dim \overline{\Gr}_\mu-d_{g_c}.
\]
These are the negatives of the two detected perverse degrees. The
constant ICs have rational forms by the strict boundary tests, so the
summand maps for these forms extend to the chosen Betti coefficients.
Closed pushforward from $\overline{Y_c}$ gives both splittings in
$\Cb(X)$.
\end{proof}

\section{Partial trace and Betti generation}\label{sec:04-trace}

We work in the Betti category of Section~\ref{sec:02-notation}, with
coefficient field $\Bbbk$. A common summand gives maps in both directions
between a shift of $I_b$ and a translate of a vacuum summand. To split
these maps we compute their composite over a fraction field.

Let $D$ run over the simple finite-dimensional $\dualG$-modules, one of
each isomorphism class. The regular Satake object is
$\mathcal R=\bigoplus_D T_D\otimes D^\vee$, with its matrix coefficient
multiplication and with the external $D^\vee$ in degree zero. The
\emph{homogeneous cohomological regular algebra} is
$\Hom^\bullet(\vac,\mathcal R\star\vac)$, with the product induced by
convolution, composition and multiplication in $\mathcal R$. In each
degree this is the union over finite sums of Schubert kernels, since
$\vac$ is compact in $\operatorname{Ind}(\Cb(X))$.

\begin{theorem}[Ginzburg]\label{thm:domaininput}
For an inclusion of connected complex reductive groups the homogeneous cohomological regular algebra, with its ordinary multiplication before shearing, is an integral domain.
\end{theorem}

Here $H\hookrightarrow G$ is a closed immersion of connected complex
reductive groups. A maximal torus of $H$ lies in a maximal torus of $G$,
and both split over $\mathbb C$. Inversion $Hg\mapsto g^{-1}H$ identifies
the integral arcs and their extended dualizing objects. A right
modification by $z$ takes $Hg$ to $Hgz$, whose left representative is
$z^{-1}g^{-1}H$. The inverse double coset exchanges the Schubert labels
of $D$ and $D^\vee$. Transporting the regular kernel by this opposition
also transports its external contragredient factor.
With the invariant volume, both entries of the Hom have the same vacuum
normalization. In this regular presentation Ginzburg's theorem gives
the domain property for the ordinary product with complex Betti
coefficients \cite[Theorem~2.1.2(ii), equation~(3.1.5) and
Corollary~3.1.6]{Gi}.

For the degree-zero algebra over $\Bbbk$, consider each coefficient
$\Hom^0(\vac,F_D)$ on a bounded pole stage containing both supports.
Take the rational dualizing vacuum $\vac_{\mathbb Q}$ and the
intermediate extension of the rational perverse line on the Schubert
cell for $D$. Their proper convolution is a rational form
$F_{D,\mathbb Q}$ of $F_D$.
Take common finite jet models for the two entries of the Hom. On each
finite-type scheme chart, a finite triangulation adapted to both
complexes computes their derived Hom with finite-dimensional cellular
cochains, which commute with extension of the coefficient field.
In simplicial degree $p$ of the action groupoid the smooth shifts
of the two pullbacks cancel in the Hom. Their ordinary pullbacks have
the same cohomological bounds as on the original chart. The Hom
complexes thus have a lower bound independent of $p$, so only finitely
many simplicial degrees enter the degree-zero descent calculation.
Field extension commutes with this calculation and with the filtered
colimit over refinements of the jet models. Hence
\[
 \Hom^0(\vac_{\mathbb Q},F_{D,\mathbb Q})\otimes_{\mathbb Q}\Bbbk
       \simeq \Hom^0(\vac,F_D).
\]

The external factors $D^\vee$ have split rational forms. Composition,
convolution and matrix coefficient multiplication commute with scalar
extension, so the whole degree-zero product is defined over
$\mathbb Q$ and extends to $\Bbbk$. A zero product of two nonzero
elements would then descend to a finitely generated subfield of
$\Bbbk$. An embedding of that subfield in $\mathbb C$ would give a
zero product of nonzero elements in the complex domain.

For a finite-dimensional $\dualG$-module $W$ let $u_W:\mathbf 1\to W^\vee\otimes W$
be the coevaluation of $W^\vee$ under $W^{\vee\vee}=W$, and let
$d_W:W^\vee\otimes W\to\mathbf 1$ be the evaluation of $W$. We use the
same symbols for their images under Theorem~\ref{thm:satake}, with the
ordinary symmetry on the representation fiber functor
\cite[Theorems~5.2.9 and~5.3.2]{Zhu}. For a local object $L$ the
\emph{partial trace} of $f\in\End^0(T_W\star L)$ is
\[
 \operatorname{ptr}_W(f)
   =(d_W\star 1_L)(1_{T_{W^\vee}}\star f)(u_W\star 1_L).
\]
For a basis $(w_i)$ and its dual $(w_i^\vee)$, these two arrows come
from $u_W(1)=\sum_i w_i^\vee\otimes w_i$ and
$d_W(\phi\otimes w)=\phi(w)$. Hence $d_Wu_W=\dim_{\Bbbk}W$, including
for reducible $W$. Both arrows have degree zero, so their actions on
$L[n]$ are their actions on $L$ shifted by $[n]$.

\begin{proposition}\label{prop:trace}
Take the summands of Proposition~\ref{prop:common} and set $Z=I_b[h'-h]$ and $Y=I_c[h']$. For a local object $L$ let $E(L)$ represent $V\mapsto\Hom^0(F_V,L)$ on finite $\dualG$-modules. Put $K=\operatorname{Frac}E(\vac)$ and $E_K(L)=E(L)\otimes_{E(\vac)}K$. If $e$ projects $T_W\star Z$ onto the indicated copy of $Y$, then
\[
 \operatorname{ptr}_W(e)
  =\frac{\dim_K E_K(Y)}{\dim_K E_K(Z)}\,1_Z .
\]
Both dimensions are finite and strictly positive.
\end{proposition}

\begin{proof}
We construct $E$ on the ambient local category, compute the rank of the
known vacuum summand $Y$, and obtain the rank of $Z$ from the trace.

\smallskip\noindent\emph{The coefficient module.}
Since finite $\dualG$-modules are semisimple and the split simple modules
have scalar endomorphisms, the rational $\dualG$-module
\[
 E(L)=\bigoplus_D D\otimes\Hom^0(F_D,L)
\]
has the required representing property. The action is on $D$, and
postcomposition gives functoriality in $L$. Put $C=E(\vac)$. Given
$f:F_V\to L$ and $c':F_{V'}\to\vac$ of degree zero, form
\[
 F_{V\otimes V'}\simeq T_V\star F_{V'}
       \xrightarrow{1_{T_V}\star c'} F_V\xrightarrow{f}L .
\]
This defines the right action $E(L)\otimes C\to E(L)$. Indeed a finite
subrepresentation of either factor corresponds to a coefficient map of
the indicated type. The formula is natural in both test representations,
and their finite subrepresentations exhaust the two factors. Associativity
is associativity of composition and convolution, and $1_{\vac}$ on the
trivial representation gives the unit.

Rigidity identifies $\Hom^0(F_D,\vac)$ with
$\Hom^0(\vac,T_{D^\vee}\star\vac)$. Reindexing by $D^\vee$ gives
$C=\Hom^0(\vac,\mathcal R\star\vac)$ with the external contragredient
factor above. In the product on $C$, denote the two adjoints by
$f^\#:\vac\to T_{V^\vee}\star\vac$ and
$(c')^\#:\vac\to T_{(V')^\vee}\star\vac$. The adjoint of the composite is
\[
 \vac\xrightarrow{(c')^\#}T_{(V')^\vee}\star\vac
     \xrightarrow{1_{T_{(V')^\vee}}\star f^\#}
     T_{(V')^\vee\otimes V^\vee}\star\vac .
\]
Multiplication of matrix coefficients in $\mathcal R$ takes their
tensor product, with the dual indices in exactly this order. This gives
the degree-zero regular product on $C$ (its opposite in the reversed
composition convention). By Theorem~\ref{thm:domaininput} $C$ is a
unital commutative domain.

\smallskip\noindent\emph{The rank of a vacuum summand.}
For a finite test representation $S$, the two duality adjunctions give
\[
 \begin{aligned}
 \Hom_{\dualG}(S,W\otimes E(L))
   &\simeq \Hom_{\dualG}(W^\vee\otimes S,E(L))\\
   &\simeq \Hom^0(F_{W^\vee\otimes S},L)
    \simeq \Hom^0(F_S,T_W\star L).
 \end{aligned}
\]
The resulting isomorphism $W\otimes E(L)\simeq E(T_W\star L)$ sends
a coefficient $f$ on $V$ to $1_{T_W}\star f$ on $W\otimes V$.
Convolving the composite defining $f c'$ by $T_W$ gives the composite
defining $(1_{T_W}\star f)c'$, so the isomorphism is $C$-linear.
Applying two kernels to $f$ gives convolution by their tensor product.
Naturality in every representation map, in particular in $u_W$ and $d_W$,
follows from the same adjunctions. After forgetting equivariance and
extending scalars to $K$ we therefore have an additive functor with
\[
 E_K(T_W\star L)\simeq W_K\otimes_K E_K(L),
 \qquad W_K=W\otimes_{\Bbbk}K .
\]
It carries the partial trace to the ordinary partial trace of linear maps.
All the coefficients here are degree-zero maps to the indicated complex,
including when that complex is shifted.

The splitting of $Y$ from $F_U$ exhibits $E(Y)$ as a summand of
$E(F_U)\simeq U\otimes C$. Since $Y$ restricts to a shifted line on its
orbit, the retraction $F_U\to Y$ is nonzero and
represents a nonzero map $U\to E(Y)$. A nonzero vector in this submodule
has a nonzero free coordinate, which survives extension to $K$. Hence
$0<r=\dim_K E_K(Y)\leq\dim_{\Bbbk}U$.

\smallskip\noindent\emph{The trace on a finite-dimensional subspace.}
Write $e=\iota\pi$ for maps $\iota:Y\to T_W\star Z$ and $\pi:T_W\star Z\to Y$
with $\pi\iota=1_Y$. On its open orbit $I_b$ is the perverse line. Restriction
on endomorphisms of its intermediate extension is injective, since the
image of a map vanishing on the orbit would be a boundary subobject.
The endomorphisms of the line are scalars, so shifting both arguments
gives $\End^0(Z)=\Bbbk$. Write $\operatorname{ptr}_W(e)=\alpha\,1_Z$.

Set $M=E_K(Z)$. The idempotent $P=E_K(e)$ on $W_K\otimes_K M$ has
image $E_K(\iota)E_K(Y)$ of dimension $r$. In the basis $(w_i)$ write
$P=(P_{ij})$ with $P_{ij}:M\to M$. Every block factors through
$\operatorname{im}P$, so
\[
 M_0=\sum_{i,j}\operatorname{im}P_{ij}
\]
is finite-dimensional. Each block preserves $M_0$ and $W_K\otimes_K M_0$
contains the entire image of $P$. The restriction of $P$ to that space
fixes its image and thus has trace $r$. Since $\sum_iP_{ii}=\alpha\,1_M$,
ordinary matrix trace on that finite-dimensional space gives
\[
 r=\sum_i\operatorname{tr}(P_{ii}|_{M_0})
   =\alpha\dim_K M_0 .
\]
Characteristic zero gives $\alpha\ne0$. Since $\alpha M\subset M_0$,
we have $M=M_0$. Thus $s=\dim_K E_K(Z)$ is
finite and positive, and $\alpha=r/s$ as asserted.
\end{proof}

\begin{theorem}\label{thm:betti}
Over $\mathbb C$, every $I_b$ occurs up to shift as a direct summand of a single $F_V$. The $F_V$ thickly generate $\Cb(X)$ and generate its Ind-completion under stable colimits.
\end{theorem}

\begin{proof}
We construct the retraction onto the shifted orbit complex and then use
the orbit intersection complexes to generate on each bounded pole stage.

\smallskip\noindent\emph{The retraction from one translate.}
Choose the two splittings of Proposition~\ref{prop:common}.
Shifting the first by $h'-h$ gives maps $\iota:Y\to T_W\star Z$ and
$\pi:T_W\star Z\to Y$ with $\pi\iota=1_Y$ for the $Y,Z$ of
Proposition~\ref{prop:trace}. Consider the two arrows
\[
 \begin{aligned}
 Z&\xrightarrow{u_W\star1_Z} T_{W^\vee}\star T_W\star Z
          \xrightarrow{1_{T_{W^\vee}}\star\pi} T_{W^\vee}\star Y,\\
 T_{W^\vee}\star Y&\xrightarrow{1_{T_{W^\vee}}\star\iota}
          T_{W^\vee}\star T_W\star Z
          \xrightarrow{d_W\star1_Z} Z .
 \end{aligned}
\]
Their composite is $\operatorname{ptr}_W(\iota\pi)$. The second arrow
therefore becomes a retraction of the first after multiplication by
\[
                    \frac{\dim_K E_K(Z)}{\dim_K E_K(Y)}\in\mathbb Q
                    \subset\Bbbk .
\]
Convolving the splitting of $Y$ in $F_U$ by $T_{W^\vee}$ and composing
the two splittings exhibits $I_b[h'-h]$ as a summand of
$T_{W^\vee}\star F_U$. Theorem~\ref{thm:satake} identifies this translate
with $F_{W^\vee\otimes U}$. In particular $E(Z)$ is now a projective summand
of the finite free $C$-module $(W^\vee\otimes U)\otimes C$, with
$C=E(\vac)$.

One can also choose an irreducible representation as the index. Write
$W^\vee\otimes U=\bigoplus_\nu V_\nu$ as a finite sum of simple modules,
including repetitions. The components $\iota_\nu:Z\to F_{V_\nu}$ and
$\pi_\nu:F_{V_\nu}\to Z$ of the two splitting maps satisfy
$\sum_\nu \pi_\nu\iota_\nu=1_Z$. At least one of these composites is a
nonzero scalar on $Z$, and dividing $\pi_\nu$ by that scalar splits $Z$
from $F_{V_\nu}$.

\smallskip\noindent\emph{Generation on bounded supports.}
Each $F_V$ is finite on a bounded support. Indeed, in a closed equivariant
affine embedding of $X$ the finitely many Schubert bounds for $T_V$ bound
the poles of a modification and its inverse. Over the product of such a
projective bound with a pole stage, the vacuum incidence requires the
inverse-modified coordinates to be integral. This is the vanishing of
finitely many negative coefficients, as can be checked in disk frames.
The incidence and the Schubert coefficient thus descend on scheme charts
to a finite jet level, with proper output map. Proper pushforward there
preserves finite constructibility and commutes with smooth inflation.

Let $\mathcal T\subset\Cb(X)$ be the thick subcategory generated by the
$F_V$. Each $I_b$ belongs to $\mathcal T$ by the retraction and closure
under shifts. A closed pole stage is a bounded union of $J$-orbits, so
Proposition~\ref{prop:bounded-strata} gives thick generation of its
bounded equivariant constructibles by its orbit intersection complexes.
Closed pushforward takes these complexes to the corresponding $I_b$
and preserves triangles and retracts. Thus $\mathcal T$ contains the
closed pushforward of every finite object from each pole stage. These
objects thickly generate $\Cb(X)$ by definition. Finally, every object
of $\operatorname{Ind}(\Cb(X))$ is a filtered colimit of objects of
$\Cb(X)$, so the $F_V$ generate it under stable colimits.
\end{proof}

\section{Specialization on translates of the basic arc}\label{sec:05-specialization}

We use the arc $\vac$ and the input framing of Section~\ref{sec:02-notation}.
Rigidity reduces the comparison for two translates to a calculation with target
$\vac$. Requiring both ends of a modification to be arcs puts its label in
the affine Grassmannian of $H$. Imposing the arc condition at the common
vertex of two modifications gives the product on these mapping complexes.

Let $D$ be the spectrum of the strict henselization at a finite place of a
number field. Write $\bar\eta,\bar s$ for its geometric generic and closed
points. We use $k=\overline{\mathbb Q}_{\ell}$ with $\ell$ invertible on $D$,
and choose compatible geometric Tate and half-Tate trivializations.
Write $\mathbf1$ for the constant sheaf with coefficients in $k$.
For a group $M$ over $D$, the groups $L^+M$ and $LM$ have values
$M(A[[t]])$ and $M(A((t)))$ on a $D$-algebra $A$. We use
$\Gr_M=LM/L^+M$.

\begin{lemma}\label{lem:specialization-classifying-stack}
Let $D$ be a strict henselization at a finite place of a number field with
$\ell$ invertible, and let $P$ be a smooth affine group of finite type over
$D$ admitting a finite stratification by products of split tori and affine
spaces over $D$.
Let $\mathcal E,\mathcal L$ be complexes on $BP$ whose pullbacks along the
trivial torsor $D\to BP$ are perfect lisse complexes. For
$z=\bar\eta,\bar s$, restriction induces a quasi-isomorphism
\[
 R\Hom_{BP}(\mathcal E,\mathcal L)
 \longrightarrow R\Hom_{BP_z}(\mathcal E_z,\mathcal L_z).
\]
\end{lemma}

This compares the maps which carry equivariant descent data.
\begin{proof}
On the nerve of the trivial torsor, the scheme in simplicial degree $m$ is
$P^m$. Let $a:P^m\to D$ have relative dimension $e$, working on components
if necessary. The compactly supported cochains $Ra_!\mathbf1$ are built by
finite triangles from shifted Tate lines. Indeed, this holds for
$\mathbb A^1$ by its smooth orientation, for $\mathbb G_m$ by removing the
origin, and for the product strata by the product formula. Localization
then gives the assertion for $P^m$. Compact-support base change and smooth
duality give the same description on each fiber and identify
\[
 R\Gamma(P^m,\mathbf1)
   \simeq R\Hom_D(Ra_!\mathbf1,\mathbf1)[-2e](-e).
\]
Sections of a Tate line on $D$ restrict isomorphically to either geometric
point in all degrees. For finite coefficients every étale covering of the
strictly local base has a section through the closed point. Passage to
$k$ uses the surjective reduction maps on constants, followed by scalar
extension.
The assertion extends to finite cones, duals and summands. It also applies
with the coefficient $\mathcal E^\vee\otimes\mathcal L$ pulled back from
the trivial torsor, since its cohomology sheaves there are finite constant
sheaves. Thus restriction is a quasi-isomorphism in each simplicial
degree. Totalizing the actual restriction maps proves the claim.
\end{proof}

\begin{theorem}\label{thm:integral-cells}
For a split Chevalley group with its fixed alcove, integral Iwahori cells admit root-subgroup coordinates. The minimal parahoric attached to a simple affine reflection has a projective-line flag with its two Bruhat strata. Reduced words together with representatives of every length-zero element of the extended affine Weyl group give the integral Demazure maps in each component. On the top cell these maps are isomorphisms.
\end{theorem}

The ordered product of the root parameters gives a section of the orbit
map over $D$, hence compatible frames on the two fibers of each cell
\cite[Proposition~11.6, Corollary~11.7 and \S\S11.2.6--11.2.7]{Haines}.

\begin{lemma}\label{lem:specialization-spherical-kernels}
Let $D$ be a strict henselization at a finite place of a number field with
$\ell$ invertible, and let $M$ be a pinned split connected reductive group
over $D$. The normalized spherical kernels of $M$ admit lifts on bounded relative
Schubert supports whose restrictions to $\bar\eta$ and $\bar s$ have the
same representation labels. The lifts may be taken in a convolution
category on which both restrictions are fully faithful on mapping complexes
and commute with convolution. The ordinary stalk of a lift along each
coweight section is a perfect lisse complex on $D$.
\end{lemma}

In particular the tensor maps and duality maps can be taken over the same
trait as their kernels.
\begin{proof}
We construct the lifts using chains of simple modifications on the affine
flag variety and then forget the flags at the two ends.

\emph{Comparison with flags.}
Put $J_M=L^+M$ and let $I\subset J_M$ be the inverse image of the chosen
Borel $B_M$ by evaluation at zero. Write $T_M$ for its pinned torus and
$C_w=I\dot wI/I$ for the cell of an element $w$ of the extended affine
Weyl group. In the coordinates of Theorem~\ref{thm:integral-cells}, the
orbit parameters are the positive affine roots sent to negative ones by
$w^{-1}$. To see which coefficients remain in the stabilizer, put
$e_\alpha=0$ for a positive finite root and $e_\alpha=1$ for a negative
one. Write $w=t^\lambda v$ with $v$ in the finite Weyl group. A root
coefficient $x_\alpha(ct^n)$ belongs to $I\cap\dot wI\dot w^{-1}$ when
\[
 n\ge e_\alpha,\qquad n-\langle\alpha,\lambda\rangle
       \ge e_{v^{-1}\alpha}.
\]
These are the conditions before and after conjugation by $\dot w^{-1}$.
Ordering the orbit parameters first thus leaves the stabilizer with the
remaining root coordinates and the torus arcs. At a sufficiently deep
jet level these give a product of $T_M$ and an affine space as a scheme.
In particular the stabilizer is smooth with connected fibers.

Let $\Omega_M$ be the stabilizer of the base alcove in the extended
affine Weyl group. Each $\tau\in\Omega_M$ preserves the positive affine
roots, so $\dot\tau$ normalizes $I$ and $C_\tau$ is a point over $D$.
Start a chain at $\dot\tau I$ for every such $\tau$, and append simple
modifications with flags $P_s/I$, where $P_s$ is the minimal parahoric
for $s$. Include the empty chain at every $\dot\tau I$. Let $\mathcal A$
be the thick envelope in the $I$-equivariant category of the proper direct
images of $\mathbf1$ from these chains to their last flag. Convolution
concatenates chains since conjugation by $\dot\tau$ permutes the simple walls.

For each such direct image $\mathcal B$, its stalk at $\dot w I$ is built
from Tate lines over $D$. For an empty chain this stalk is $\mathbf1$ at
its point and zero off it. Appending $s$ integrates the preceding
coefficient on $\dot w P_s/I$. If $w_-$ is the shorter of $w,ws$, the
projective line of Theorem~\ref{thm:integral-cells} has section $\dot w_- I$
and affine-line complement in $C_{w_-s}$. On that line the root section
trivializes the coefficient by equivariance. The closed-open triangle
proves the assertion by induction, and proper base change identifies the
stalk on each fiber. The same holds for costalks along the cells.
If the chain has relative dimension $b$ and
$j_w:C_w\hookrightarrow LM/I$ has source of relative dimension $d$, then
on the flag variety relative duality gives
\[
 j_w^!\mathcal B
   \simeq (j_w^*\mathcal B)^\vee[2(d-b)](d-b).
\]
Here the chain is smooth over $D$ and the endpoint map is proper.
Dualizing the lisse restriction commutes with both fiber restrictions.

The objects $j_{w,!}\mathbf1$ generate $\mathcal A$. On each orbit the
cohomology sheaves of $j_w^*\mathcal B$ are constant also equivariantly.
Their descent automorphism on the connected stabilizer is locally constant
and equals the identity at the unit. Truncation on the orbit and
localization in Bruhat order express $\mathcal B$ in terms of the
$j_{w,!}\mathbf1$. Conversely write $w=\tau s_1\cdots s_m$ with
$\tau\in\Omega_M$ and $s_1\cdots s_m$ reduced in the affine Weyl group.
By Theorem~\ref{thm:integral-cells}, the chain of this word starting at
$\dot\tau I$ is an isomorphism over $C_w$. Its boundary maps to smaller
cells in the same component. Starting from the point kernel at $\dot\tau I$,
induction on $m$ in the localization triangle puts $j_{w,!}\mathbf1$ in
$\mathcal A$. Only the reduced supports of the closed unions enter this
argument.

By adjunction, maps from $j_{w,!}\mathbf1$ to $\mathcal B$ are cochains
of the orbit stabilizer with coefficient $j_w^!\mathcal B$ at its
section. Lemma~\ref{lem:specialization-classifying-stack} compares these
cochains. One may use any sufficiently deep jet group here. Each further
congruence kernel has a filtration by vector groups, whose powers have
the cohomology of a point, so descent along the extra kernel preserves
the maps. Exactness in both variables now proves full faithfulness on
$\mathcal A$. In either fiber the same orbit truncation and localization
generate all bounded $I$-equivariant constructibles of finite Schubert
support. Both restrictions are therefore essentially surjective there.

\emph{Forgetting the two flags.}
Let $u:[I\backslash LM/I]\to[J_M\backslash LM/J_M]$ forget both Borel
reductions. Its fibers are products of two copies of $M/B_M$. For each
flag bundle take the top power of the first Chern class of the relative
anticanonical line. Cup product with this class followed by the proper
trace splits pullback after division by its degree. This degree is a
positive integer and is invertible in $k$. The splitting commutes with
restriction to both fibers. Take the relative spherical complexes $A$ of
bounded support such that $u^*A\in\mathcal A$. Restriction on their mapping complexes
is a retract of restriction on the corresponding two-flag mapping
complexes, hence is fully faithful.

For $B'\in\mathcal A$, the object $u^*u_*B'$ is the $I$-convolution of
$B'$ with the constant on $J_M/I$ on each side. The two extra flags in
this convolution are exactly the fibers of the forgetful map. The
constant on $J_M/I$ belongs to $\mathcal A$ by its Bruhat filtration.
Consequently $u_*B'$ belongs to the relative spherical category. Given a
spherical kernel in a fiber, lift its two-flag pullback to $\mathcal A$.
The kernel is a summand of the pushforward of this pullback by the flag
splitting. Full faithfulness lifts its projector, which splits in the
relative category. For two spherical lifts, inserting one Borel reduction
at their common vertex gives the $I$-convolution of their two-flag
pullbacks. The same flag splitting exhibits the pullback of their
spherical convolution as a summand. This proves closure under convolution.
Descent of the exterior product on the frames and proper base change for
the endpoint projection identify both fiber convolutions.

The ordinary stalks and the costalks on every flag cell of a lifted
complex have the same bounds on the two fibers, by the calculation for
$\mathcal B$ and passage to its thick envelope. For the lift of a generic
simple kernel, the normalized constant on the dense cell and the strict
support and cosupport bounds on the boundary thus hold in the special
fiber. They characterize the same Schubert intermediate extension.
Here smooth pullback to a flag bundle, shifted by its relative dimension,
detects the intermediate extension. The ordinary stalk at a coweight
section is read by taking the standard flags there. Geometric Satake
identifies the resulting Schubert labels with their highest weights
(Theorem~\ref{thm:satake}, \cite[Theorems~5.2.9 and~5.3.2]{Zhu}).
\end{proof}

\begin{theorem}\label{thm:betti-etale}
For a finite-type morphism of complex algebraic schemes and a constructible torsion coefficient sheaf, analytification identifies the \'etale higher direct images with the corresponding classical higher direct images. For constructible complexes with finite coefficient systems this comparison is compatible with the derived operations and composition. Passing to the compatible $\ell$-power systems gives the rational-adic comparison for the finite-type Schubert and incidence complexes used here.
\end{theorem}

In particular the comparison carries the proper endpoint maps on
bounded flags and the adjunction maps for their closed subspaces to
the corresponding Betti maps
\cite[Expos\'e~XVI, Th\'eor\`eme~4.1]{SGA4}, \cite[\S6.1]{BBD}.

\begin{proposition}\label{prop:generated}
Fix a split integral model of the homogeneous data over a localization of the integers of a number field. After a finite extension for compatible split torus data and one localization, geometric specialization identifies the additive graded Hom spaces of the vacuum translates, compatibly with composition and Hecke convolution, over the geometric generic and special fibers. The same open works for all representation labels, residue degrees and invertible coefficient primes.
\end{proposition}

Taking the same representation at both ends gives, in particular,
equality of the dimensions of the degree-zero endomorphism spaces.
\begin{proof}
We choose the open before fixing a kernel, calculate maps into the arc
on a bounded incidence, and use flags of modifications to identify their
products.

\emph{The arithmetic open.}
Over a finite number-field extension choose $T_H\subset B_H$ in $H$
and $T_G\subset B_G$ in $G$ with $T_H\subset T_G$ and $B_H\subset B_G$.
One can put $B_H$ in a Borel of $G$ and extend $T_H$ inside that Borel.
The determinant of $\operatorname{Lie}(G)/\operatorname{Lie}(H)$ has
trivial $H$-character, since both adjoint determinants are trivial.
A generator of the dual determinant line over the number field thus gives
an invariant volume by translation. Its normalization uses only this
trivial character. The auxiliary flags, their split pinnings, the closed
inclusion, the smooth torsor $G\to H\backslash G$ and this volume are
data of finite presentation. Spread them over one open of the ring of
integers of the extension.
Remove from the original base the images of its excluded places and the
places over rational primes ramified in the extension field over
$\mathbb Q$. At each remaining place and any place above it the geometric
residue fields can be identified. The local ring upstairs is essentially
étale over $\mathbb Z_{(p)}$ for the underlying prime $p$. With compatible
geometric points their strict henselizations agree. We use the given
embedding $\iota:H_D\hookrightarrow G_D$ on this trait.

\emph{The two arc conditions.}
Put $J_H=L^+H$, $J_G=L^+G$. The constant arc $H$ has stabilizer $J_H$.
Every arc lifts locally in the parameter to a $G$-frame on the disc.
Indeed, choose a section of the smooth $H$-torsor at $t=0$,
lift it over each nilpotent thickening on an affine parameter chart by
smoothness, and take the limit by affineness. Thus the arc substack is
$BJ_H$ over $D$ and on either fiber. In an input frame at $H$, let
$gJ_G$ range over a bounded Schubert support $Q\subset\Gr_G$. The output
$Hg$ extends to the disc
exactly when, locally, $g=hu$ with $h\in LH$ and $u\in J_G$. Two such
$h$ differ on the right by $J_H$. Thus the endpoint condition gives
\[
 Q_H=\Gr_H\times_{\Gr_G}Q,\qquad
 \mathcal I_Q=[J_H\backslash Q_H].
\]
The stack $\mathcal I_Q$ has two projections $p_1,p_2$ to $BJ_H$, given
by the input and output frames.

This condition is closed over $D$ and commutes with fiber base change.
For generators of the affine coordinate ring of $X$, impose vanishing of
the negative coefficients of their values at $Hg$. In a faithful matrix
embedding, a Schubert bound bounds the poles of $g$ and $g^{-1}$, and hence
of these finitely many regular functions on $G$. Their vanishing descends
under change of frame. Uniqueness of the extension follows from
$A[[t]]\hookrightarrow A((t))$. Only finitely many $H$-coweights occur
on $Q_H$. Their images under the injection $X_*(T_H)\to X_*(T_G)$ lie
in the finite Weyl orbits of the $G$-coweights in $Q$. We can therefore
compute on a finite union of $H$-Schubert closures. In an output frame
the bound is inverted. The equations for integrality of the
inverse-transported input cut out the source of the output map inside
the product of the output chart with this projective modification bound.
Projection to the output chart is therefore proper. The same finite
coefficient equations work for partial products on a bounded flag.

\emph{Maps into the arc.}
Let $\mathcal T$ be a relative spherical kernel supported on $Q$ as in
Lemma~\ref{lem:specialization-spherical-kernels}. Write $r\mathcal T$
for ordinary restriction of its input-framed coefficient to $Q_H$ with
$J_H$-equivariance. Define the complex
\[
 C_D(\mathcal T)=
 R\Hom_{BJ_H}\bigl((p_2)_*r\mathcal T,\mathbf1\bigr).
\]
In a fiber $z$ the same formula gives the actual
$R\Hom(\mathcal T_z\star\vac_z,\vac_z)$. To see this, let $j$ be the
closed arc inclusion in a pole stage, $v$ the output map with input
on that arc, and $i$ the inclusion imposing integrality also at the
output. The square with sides $v,j,i,p_2$ is Cartesian by the disc
lifting calculation. Proper adjunction followed by
$v^!j_*\simeq i_*p_2^!$ computes maps into the extended dualizing arc.
On the input frame $i$ cuts only the finite label. The unit from its
coefficient to $i_*i^*$ of that coefficient, tensored with the input
arc, therefore computes maps into any object under $i_*$. This gives
the ordinary restriction $r$. At a common jet level the two arc factors
carry the same dualizing shift and twist on the classifying stack.
They cancel in the Hom, and the invariant volume has trivial character.
The closed unit acts only on the label and hence commutes with smooth
inflation of the frame. Proper base change does the same for the
endpoint projection, so the calculation descends on the frame nerve at
any common refinement of the jet levels.

The complex $(p_2)_*r\mathcal T$ commutes with both fiber restrictions
by proper base change. Pull it back to the trivial output torsor. It is
the compactly supported cohomology of the bounded $H$-Grassmannian
incidence, with the coefficient transported to the output frame by
inversion. Filter this bound by $H$-Iwahori cells. For a coweight $\nu$
take the shortest representative of $t^\nu W_H$, where $W_H$ is the
finite Weyl group of $H$. It sends positive finite roots to positive
affine roots, so projection from the full flag to $\Gr_H$ retains every
root coordinate of its cell. The section of
Theorem~\ref{thm:integral-cells} therefore trivializes the coefficient
on this output cell by equivariance. Its value is the stalk of the input-framed
kernel at $t^{-\iota_*\nu}$. This is perfect lisse by
Lemma~\ref{lem:specialization-spherical-kernels}.
An affine cell of dimension $d$ contributes this stalk shifted by
$[-2d](-d)$. Localization makes the output complex perfect lisse on
the trivial torsor. The connecting maps of these relative localization
triangles restrict to the connecting maps on both fibers.
At finite jet level $J_H$ is an extension of $H$ by successive vector
groups. The constant loops split evaluation, and the higher coefficients
at the identity give affine coordinates. The Bruhat cells of $H$ have
the form $T_H\times\mathbb A^n$, so these jet groups satisfy
Lemma~\ref{lem:specialization-classifying-stack}. Applying it to the
output complex and $\mathbf1$ gives quasi-isomorphisms
\[
 C_{\bar\eta}(\mathcal T_{\bar\eta})
 \ \longleftarrow\ C_D(\mathcal T)\
 \longrightarrow\ C_{\bar s}(\mathcal T_{\bar s}).
\]
The nerve has a common lower cohomological bound on its coefficients,
so only finitely many simplicial degrees contribute in any fixed total
degree. In particular the cohomology spaces here are degreewise finite.

\emph{Composition and the action.}
On a flag for a word of kernels, first impose integrality at the final
vertex. Requiring it also at each intermediate vertex cuts out a closed
subspace. Choosing disc frames at these vertices identifies that subspace
with the bounded $H$-flag. For two kernels $\mathcal T,\mathcal S$, proper
base change to the endpoint incidence followed by the unit
$\mathcal K\to (i_{\rm mid})_*i_{\rm mid}^*\mathcal K$ on the flag
coefficient at the middle closed inclusion gives
\[
 r(\mathcal T\star\mathcal S)\longrightarrow
       r\mathcal T\star_H r\mathcal S .
\]
On frames the restricted coefficient is the exterior product of the two
restrictions. For further vertices, units for nested closed inclusions
compose to the unit of the composite. Forgetting a vertex pushes this
unit along the proper flag projection. Both operations commute with
fiber pullback. For the identity modification the middle inclusion is
the identity.

Explicitly, a bounded $H$-kernel $\mathcal L$ acts on a coefficient $E$
on $BJ_H$ by $P_{\mathcal L}(E)=(p_2)_*(\mathcal L\otimes p_1^*E)$,
using its own modification bound. Given $\alpha\in C_D(\mathcal T)$
and $\beta\in C_D(\mathcal S)$, their product is the composite
\[
 P_{r(\mathcal T\star\mathcal S)}(\mathbf1)
 \longrightarrow P_{r\mathcal T}P_{r\mathcal S}(\mathbf1)
 \xrightarrow{P_{r\mathcal T}(\beta)}P_{r\mathcal T}(\mathbf1)
 \xrightarrow{\alpha}\mathbf1 .
\]
The first arrow inserts the middle closed unit. In either fiber it is
the closed-adjunction unit used to map into the intermediate arc, so the
composite is $\alpha_z\circ(\mathcal T_z\star\beta_z)$ under the
mapping-complex calculation. The same maps of complexes give the
product in every degree with the usual shifts.

For finite-dimensional representations $U,V$, rigidity gives
\[
 R\Hom(F_U,F_V)\simeq R\Hom(F_{V^\vee\otimes U},\vac).
\]
Composition through $F_V$ uses the product just computed and insertion
of $k\to V\otimes V^\vee$ at the common label. Convolution of a
map with an additional kernel uses the corresponding evaluation on the
added dual pair. These are maps of the relative spherical lifts by
Lemma~\ref{lem:specialization-spherical-kernels}, and the flag
construction is natural in all kernel maps. This proves the graded
comparison with its composition and action.

\emph{Comparison with the Betti fiber.}
Extend the fixed number-field embedding to an embedding of the geometric
generic field in $\mathbb C$. Under this field extension the stalks and
costalks of the spherical lifts retain their bounds by the proper
pushforward and smooth duality calculation in
Lemma~\ref{lem:specialization-spherical-kernels}. Thus the kernels
keep their labels. Proper base change identifies the output complexes
on the trivial torsor. On each term of its nerve the coefficient is
pulled back from that point. The ordinary cochains of the jet-group
power are the shifted dual of its compactly supported cochains by
Lemma~\ref{lem:specialization-classifying-stack}, and the latter commute
with field extension. Thus extension to $\mathbb C$ identifies the
geometric generic mapping complexes. Theorem~\ref{thm:betti-etale} now applies on the
complex finite-type flags, incidences and jet-group powers. It carries
the proper pushforwards and the units at the closed vertices to their
Betti counterparts. Totalizing in each degree gives the Betti
identification with the coefficients of Section~\ref{sec:02-notation}.

The Schubert bounds and jet levels may grow with the word. Their root
coordinates and incidence equations are defined over the open already
chosen. The flag degrees are divided out in the characteristic-zero
coefficient field. Thus the comparison holds on this open for every
label and every $\ell\ne p$. Extending a finite residue field gives the
same geometric fiber.
\end{proof}

\section{One-pole charts over a single arithmetic open}\label{sec:06-charts}

We retain the right-action convention and the dimension normalization of
Section~\ref{sec:02-notation}. We compare a vacuum convolution on two
geometric fibers by testing it on bundles on $\mathbb P^1$ with one
allowed pole. The pole bound and the test scheme can grow with the
coweight. The arithmetic open must be chosen before either of them.

Write $S=\operatorname{Spec}R$ for the arithmetic base. At a closed
point of $S$ we take the strict henselian discrete valuation trait $D$.
For geometric nearby cycles we extend its valuation to an algebraic
closure of its fraction field and use the resulting rank-one valuation
ring. Write $\bar\eta,\bar s$ for the resulting geometric fibers. All
the schemes to which we apply nearby cycles are separated and of finite
presentation over the trait. We fix a prime $\ell$ invertible on $D$
and use $k=\overline{\mathbb Q}_{\ell}$. Universal local acyclicity
means that the maps from geometric stalks to cohomology on the
local geometric generizations are isomorphisms after every base
change. We use the rational coefficients of setting (C)
in \cite[Theorems~1.7 and~1.9]{HS}.

\begin{theorem}[Hansen--Scholze]\label{thm:hs}
For separated schemes of finite presentation over a rank-one valuation ring with algebraically closed fraction field, in the rational-adic constructible theory with invertible coefficient prime, the universally locally acyclic extension from the generic fiber identifies geometric nearby cycles with its special fiber. In the fiberwise perverse normalization this nearby-cycles functor is perverse exact.
\end{theorem}

Over the valuation ring with algebraically closed fraction field, let
$j_{\bar\eta}$ and $i_{\bar s}$ denote the fiber inclusions. In this
description the functor is $i_{\bar s}^*Rj_{\bar\eta,*}$. Generic
restriction on universally locally acyclic complexes is an equivalence
with inverse $Rj_{\bar\eta,*}$. The relative perverse bounds on these
complexes are tested on geometric fibers. The valuation spectrum is
irreducible, as required in setting (C). In particular the functor
uses the ordinary perverse degree on each fiber.

We use two models on the geometric generic fiber. The toroidal chart
records the valuation of a loop. The affine degeneration tests its
orbit by integral equations. Both models come from characteristic-zero
spherical geometry \cite[Proposition~2.2.4, Theorem~2.2.5,
Remark~2.2.6 and the proofs of Lemmas~2.3.9--2.3.10]{SW}.

\begin{theorem}\label{thm:spherical-models}
For the characteristic-zero spherical homogeneous space there is a smooth proper toroidal embedding with a toric open chart times the adapted unipotent radical. The toric fan has support the valuation cone and the translates of the chart cover the embedding. The affine degeneration over the toric base of the opposite cone has the product open cell, with its distinguished section, and trivializes after pullback to the full torus on the dense base. In these coordinates inversion of the torus parameter identifies the translated basepoint with that section.
\end{theorem}

\begin{setup}\label{setup:charts-spherical}
For the model of Proposition~\ref{prop:generated}, choose the
embedding and degeneration of Theorem~\ref{thm:spherical-models}
over the geometric generic field. Write $\mathcal V$ for the right
valuation cone, $X^\circ=x_0B$ for the open Borel orbit and
$x_a=x_0t^a$ for the slice representative of $a\in\valmon$. In the
compactification $\overline X$ the toroidal chart is
$\overline A_X\times U_P$, where $U_P$ is the unipotent radical of
the adapted parabolic. Its intersection with $X$ is $A_X\times U_P$.
Let $D_{\mathrm{tor}}$ be the affine toric base for the image of
$-\mathcal V$ modulo its lineality space. For $u\in A_X$ write
$\bar u$ for its image in the dense torus of $D_{\mathrm{tor}}$.
In the affine family $\mathfrak X\to D_{\mathrm{tor}}$, write $s$ for
the section $v\mapsto(x_0,v)$ of the product open
$X^\circ\times D_{\mathrm{tor}}$, and $\mathfrak X^\bullet$ for the
union of its $G$-translates. The comparison morphism
$p:X\times A_X\to\mathfrak X$ is $G$-equivariant and satisfies
\[
                    p(x_0u,u^{-1})=s(\overline{u^{-1}}).
\]
\end{setup}

\begin{lemma}\label{lem:charts-orbits}
Let $H\subset G$ be the split reductive homogeneous model of
Proposition~\ref{prop:generated}, with $X$ smooth affine and the
geometric generic fiber spherical with connected open Borel stabilizer.
Then after a finite extension of the number field there is one nonempty
arithmetic open on which, in every geometric fiber, the $J$-orbits are indexed by
$a\in\valmon$, every bounded pole stage has finitely many orbits, and
each actual stabilizer has smooth connected jet images. For every $a$,
membership in its orbit on a bounded stage is a relatively locally
closed condition given by finitely many coefficients.
\end{lemma}

\begin{proof}
We spread the two models in Set-up~\ref{setup:charts-spherical},
use the proper chart to obtain representatives, and use the affine
chart to distinguish them and compute their stabilizers.

\smallskip\noindent\emph{A finite list of data.}
Work first over the geometric generic field, where
Theorem~\ref{thm:spherical-models} applies to $X$. Choose a closed
equivariant embedding of $X$ in a representation $M$ from a finite-dimensional
$G$-stable space of generators of the affine coordinate ring. Include
the embedding, a pinned identification with the split Chevalley form
of $G$, the split tori and their quotient, $x_0$, its stabilizer,
and the invariant volume in the data. Fix also a faithful
matrix representation of $G$ and an affine model for the homogeneous
space $\mathrm{GL}_N/G$, with its quotient torsor. After a constant
conjugation of $H$ we may take $x_0$ to be the identity coset.
The open Borel stabilizer $B_{x_0}$ is smooth and geometrically
connected. Its torus image is a connected subtorus, the kernel of
$T\to A_X$ in the adapted open cell. The character lattice of the
quotient is therefore saturated. The map on cocharacters is onto and
the quotient of split tori admits a splitting.

The morphism $G\times D_{\mathrm{tor}}\to\mathfrak X^\bullet$ given
by $(g,v)\mapsto s(v)g$ is smooth and surjective. Indeed, retaining
also the translated flag gives the quotient by $B_{x_0}$. Its target
is the open incidence in $\mathfrak X^\bullet\times G/B$ consisting
of points in open Borel position. Forgetting the flag is smooth on
this open, and the translates of the product chart give surjectivity.
Take finitely many translates covering $\overline X$ by
quasi-compactness. The finite fans specify toric schemes over the
integers. The embeddings, the torsors $G\to X$ and
$\mathrm{GL}_N\to\mathrm{GL}_N/G$, the two product charts,
the chosen translates and the orbit map are all of finite
presentation. They and their defining identities descend to a
single finite number-field extension and then over a localization
of its integers. Spread $\overline X$ as a proper model and spread
the isomorphisms with their inverses. In particular the identity
for $p$ spreads as an identity of morphisms on the whole torus.
For the chart cover remove the image of its uncovered locus.
For the orbit and torsor maps remove the images of their nonsmooth
loci and of the points of their targets they miss. For $B_{x_0}$
remove the places where a fiber fails to be smooth and geometrically
connected. The images of these failure loci are constructible and
miss the generic point of the arithmetic curve. Each is therefore
a finite set of closed points.
Finally retain the invariant volume with its inverse trivialization
and the nonzero weight coordinates of $x_0$ as units. Their
denominators and zeros cost finitely many more places. Take the
complement of this entire finite set.

\smallskip\noindent\emph{Representatives and their distinction.}
On the geometric generic fiber the labels are those of
Theorem~\ref{thm:cartan-inputs}. Work now over an algebraically
closed extension of any remaining residue field. A point of $X(F)$
extends to $\overline X(O)$ by properness. A constant translate moves
its closed point into the toroidal chart. Its unipotent coordinate
belongs to $U_P(O)$, and its torus coordinate is $t^a u$ with
$u\in A_X(O)$. Extension to the toric chart means that $a$ belongs to
a cone of its fan. Absorbing $u$ by a lift to $T(O)$ gives the
representative $x_a$.

For such an $a$ the parameter $\epsilon_a=\overline{t^{-a}}$ extends
over the disk, by the definition of $D_{\mathrm{tor}}$. The condition
$s(\epsilon_a(0))\gamma(0)\in X^\circ\times\{\epsilon_a(0)\}$ on
$\gamma\in J$ is the inverse image of a dense open of $G$. It is
equivalent to $x_a\gamma\in x_aB(O)$. In fact, an arc with this
reduction belongs to the product open. The smooth map
$B\to X^\circ$ lifts a choice of frame at its center through the
successive disk thickenings. The identity for $p$ gives the
equivalence on the puncture, and reduction gives the converse. If
$x_b=x_a\gamma_0$, the open for $b$ and the translate by
$\gamma_0^{-1}$ of the open for $a$ meet, since their reductions
are dense opens of the connected group $G$. Hence $x_aB(O)$ and
$x_bB(O)$ meet. On $X^\circ$ each character $\chi$ of $A_X$ gives
a Borel eigenfunction whose order on $x_a B(O)$ is
$\langle\chi,a\rangle$. The characters separate cocharacters, so $a=b$.

On either geometric fiber the weights $\chi$ of the nonzero
coordinates of $x_0$ are trivial
on the kernel of $T\to A_X$, which fixes $x_0$. On the pole bound
$t^{-m}M(O)$ they impose $\langle\chi,a\rangle\geq-m$ in the
slice. On each fan cone the resulting rational polyhedron is bounded.
An unbounded one has a nonzero integral recession vector $v$. Then
$x_0t^v$ is integral in $M$, hence in the closed subscheme $X$.
Every integral point lies in $x_0J$, by smooth lifting for $G\to X$.
This contradicts the distinction of $v$ and $0$. There are finitely
many cones, and thus finitely many eligible lattice points.

\smallskip\noindent\emph{The stabilizer and the family test.}
Over either geometric fiber pull back the stabilizer of $s$ along
$\epsilon_a$ to obtain a closed
disk group $\mathcal H_a\subset G_O$. It is smooth, by base change
from the smooth orbit map. On the puncture it stabilizes $x_a$.
For every fiber algebra $L$, equality with the standard section after
inverting $t$ is equality over $L[[t]]$ whenever both sections are
integral. This follows from separatedness and the injection
$L[[t]]\hookrightarrow L((t))$. Thus $\mathcal H_a(L[[t]])$ is the
actual stabilizer in the output frame. At $x_a=Hg$ conjugation by $g$
identifies it with $S_g$.

Let $Q$ be the special fiber of this disk group. Its intersection with
$B$ is $B_{x_0}$, by the product chart. The orbit $QB/B$ is open in
$G/B$ since its inverse image in $G$ is the inverse image of the open
$B$-cell under $g'\mapsto s(\epsilon_a(0))g'$. The map
$Q\to QB/B$ is smooth with fibers the cosets of $B_{x_0}$, by the
smooth orbit map for $B$ on that cell. The base is irreducible and
the fibers are connected, so $Q$ is connected. The reductions of
$\mathcal H_a$ modulo $t^n$ give closed subgroups in the corresponding
$G$-jets. Reduction from level $n+1$ to $n$ is smooth surjective,
with vector kernel $\operatorname{Lie}(Q)\otimes ((t^n)/(t^{n+1}))$.
On affine tests one lifts successively by smoothness and takes the
limit by affineness. Each jet group is therefore the true image of
the arc stabilizer, and all the images are smooth and connected.
The arc stabilizer is connected as well, since an idempotent in
its coordinate ring descends to a finite jet level. Another point
of the orbit conjugates these stabilizers by an element of $J$,
which also conjugates their true images at each jet level.

For a family $x$ in an output disk frame the orbit condition is
\[
      p(x,t^{-a})\in\mathfrak X(L[[t]]),\qquad
      p(x,t^{-a})(0)\in\mathfrak X^\bullet(L).
\]
These formulas apply also to algebras $L$ over the arithmetic base.
On this locus the smooth orbit map lifts a frame at the center
étale locally and then over $L[[t]]$. Trivializing on the puncture
recovers $x_a$ up to that frame. The section identity proves the
reverse inclusion on all tests. On a fixed pole bound, a finite set
of affine generators evaluated at $(x,t^{-a})$ has a common lower
Laurent bound. Only its negative coefficients must vanish, and the
open condition uses its constant coefficients. The conditions are
invariant under a change of output frame and descend.
\end{proof}

We use the intersection motives for the split group and the integral
Demazure models for its affine flag
\cite[Notation~2.1, Definition~2.7, Theorem~2.8, Proposition~2.15,
Lemma~2.18 and Corollary~2.20]{RS}
\cite[\S11.2.6 and Corollary~11.15]{Haines}.

\begin{theorem}\label{thm:integral-schubert}
For a split Chevalley group over the arithmetic bases of the stratified Tate construction, the equivariant Schubert intersection motives on a finite Schubert bound have compact stratified Tate realizations. With the coefficient prime inverted, their geometric realizations are the normalized intersection complexes on the fibers. For split integral affine flags the reduced-word Demazure schemes and the Schubert cells are defined over the integers, with the indicated reduced Schubert fibers.
\end{theorem}

\begin{lemma}\label{lem:charts-schubert}
Let $G$ be a split pinned Chevalley group and $\ell$ a prime.
On a spherical Schubert bound for the loop variable $t$, let
$\mathcal T$ be the rational-adic realization over $\mathbb Z[1/\ell]$
of its equivariant intersection motive in
Theorem~\ref{thm:integral-schubert}. Then $\mathcal T$ is universally
locally acyclic over $\mathbb Z[1/\ell]$ and on every arithmetic
trait over this base. Its geometric fibers have the perverse
Schubert normalization.
\end{lemma}

\begin{proof}
We prove local acyclicity for extension by zero from each Iwahori
cell and then apply the cell filtration to $\mathcal T$.

\smallskip\noindent\emph{Extension by zero from a cell.}
Use the full affine flag of $G$ over $\mathbb Z[1/\ell]$.
For an Iwahori cell indexed by $w$ take the integral Demazure
morphism for a reduced word of $w$ in
Theorem~\ref{thm:integral-schubert}. At a simple reflection the
quotient of its minimal parahoric by the Iwahori is $\mathbb P^1$,
with the identity section as closed position. The proper tower
therefore has one such divisor for each letter. Intersecting any
set of the divisors gives the tower in which those flags equal the
preceding ones. Every other stage is a $\mathbb P^1$-bundle, so
every such intersection is smooth over the base. A length-zero
factor translates the tower by its integral representative. On the
open positions the reduced word gives the ordered root coordinates
of the cell. A closed position omits a letter and its image has
smaller Bruhat length. The open complement is thus the full preimage
of the cell and maps isomorphically to it. The constant sheaf of this
complement, extended by zero to the tower, is represented by the
alternating complex of the constant sheaf of the tower and the
closed pushforwards of the constant sheaves of all nonempty
intersections. On a boundary stalk this is the augmented complex
of the simplex of divisors containing the point. On an open stalk
only the constant line remains.

A smooth scheme over the base has universally locally acyclic
constant sheaf. Proper pushforward preserves universal local
acyclicity by proper base change, and the defining specialization
isomorphisms are preserved under cones and retracts. The alternating
complex is therefore universally locally acyclic. Its direct image
by the proper Demazure map is $j_{w,!}k$ for the cell inclusion
$j_w$, by functoriality of extension with proper supports. This also
applies to its Tate twists and shifts.

\smallskip\noindent\emph{The Schubert coefficient.}
Apply the motivic statement of Theorem~\ref{thm:integral-schubert}
over $\mathbb Z[1/\ell]$. Each Iwahori cell in the full flag projects
into a single spherical stratum. The restriction of the pulled-back
intersection motive is compact and Tate on the cell. A compact
object of the category generated under colimits by the Tate lines
belongs to their thick subcategory. Realization therefore expresses
the cell restriction of $\mathcal T$ by finite cones, shifts and
retracts of the relative Tate lines. On the inverse image of the
spherical bound there are finitely many cells. Successive open-closed
localization triangles express a constructible complex in terms of
the extensions by zero of its ordinary cell restrictions. The
calculation of $j_{w,!}k$ therefore gives
universal local acyclicity of the pullback of the spherical
complex. The projection from the full flag is smooth surjective
with fiber $G/B$. Smooth base change and descent give universal
local acyclicity on the Grassmannian bound. The geometric fiber
identification is that of Theorem~\ref{thm:integral-schubert}.
Pulling the realized complex to any trait preserves universal
local acyclicity. The towers are defined over the integers for
every length of word.
\end{proof}

For families of bundles on the curve, we use affine disk gluing
\cite[Theorem~1.4.3]{Zhu}. For the framed presentations we
use rational-adic descent \cite[Theorem~2.2]{HS} and its
extraordinary-pullback formulation on quotient charts
\cite[\S\S5.2.8--5.3.1]{BKV}.

\begin{theorem}\label{thm:trait-descent}
Formal disk gluing holds for finite projective modules in the affine Beauville--Laszlo gluing square and hence for the framed bundle modifications used here. Constructible rational-adic complexes satisfy descent for proper surjections and for \'etale covers, with the extraordinary conventions obtained on admissible quotient charts by smooth descent.
\end{theorem}

Put $C=\mathbb P^1_S$, $o=0$ and $U=C-\{o\}$. Write $\mathcal Z$
for the stack of $G$-bundles on $C$ with an $H$-reduction on $U$.
In a disk frame, inversion of the usual $G/H$ coordinate of the
reduction gives the right $H\backslash G$ coordinate. Restriction
to the disk and its puncture gives $r$ from $\mathcal Z$ to the local
quotient. By Theorems~\ref{thm:trait-descent} and~\ref{thm:gluing-inputs},
a bundle on $U$, a disk bundle, and an identification on the puncture
glue functorially. On an affine base $\operatorname{Spec}L$, the
affine square at the pole uses $L[t,t^{-1}]$ and $L[[t]]$ over
$L((t))$. A bundle with reduction has \emph{type $a$} when its
image by $r$ belongs to the orbit of $x_a$. A globalization of
$x_a$ is such a bundle with a disk identification giving the
representative $x_a$.

\begin{lemma}\label{lem:charts-detector}
For the split homogeneous model and the arithmetic open of
Lemma~\ref{lem:charts-orbits}, let $D$ be the strict localization
at a geometric closed point, and take $\ell$ invertible on $D$.
Then for every $a\in\valmon$
there is a separated scheme test $A'$ of finite presentation over $D$,
smooth over a bounded one-pole stack near a globalization of $x_a$,
on which the type-$a$ locus $i:Z'_a\hookrightarrow A'$ is closed,
smooth of constant relative dimension over $D$, and meets the
geometric special fiber. On either geometric fiber the normalized
extraordinary test preserves the two perverse bounds. For every label
$b$ in the bound it takes $I_b$ to the middle extension of the
ordinary perverse lines on the inverse image of its orbit.
\end{lemma}

\begin{proof}
We construct the chart, lift the type condition over nilpotent
thickenings, and compute the normalization on its strata.

\smallskip\noindent\emph{A closed stratum on a scheme.}
Choose an integral lift $\lambda$ of $a$ and glue trivial bundles with
transition $t^\lambda$, using the trivial outside reduction and
the right-action convention. This gives a section $z_a$ over the
trait. Choose a pole bound $m$ containing $x_a$ and a quasi-compact
open of $\Bun_G(C)$ containing the output bundle of $z_a$. On such
an open the bounded one-pole stack is of finite presentation. Indeed
the sections in the associated vector bundle $M_{\mathcal E}(mo)$
for an output bundle $\mathcal E$ are represented locally by the
kernel of a map of vector bundles. The map is the differential of a
two-term complex computing relative curve cohomology, also after
base change. One obtains it by twisting farther into the range of
vanishing $H^1$ and restricting to the added effective divisor. The
equations of $X\subset M$ impose finitely many closed conditions on
these sections after their poles are cleared.

For a scheme presentation one can bound the associated bundles in a
faithful linear representation, twist until they are generated with
vanishing $H^1$, and choose a basis of their sections. The framed
bundles form an open in a Quot scheme. A $G$-reduction is a section
of the associated $\mathrm{GL}_N/G$-bundle. Its affine presentation
again gives finite section equations on $C$. Changing the basis is
a smooth frame torsor. Equivalently, take a smooth atlas of the
bounded stack and an affine open through a lift of the special point
of $z_a$. Denote this scheme by $A$, and keep its smooth relative
dimension $n$ over the stack constant. One may include globalizations
of all the finitely many labels on a bound by taking a finite union
of such charts.

The finite coefficient test in Lemma~\ref{lem:charts-orbits} cuts out
the type-$a$ substack over the trait. To lift a point of it across a
square-zero extension $L'\twoheadrightarrow L$, choose a disk frame
putting the reduction in the form $x_a$, étale locally on the affine
base. Such a frame exists by the orbit test on families. The outside
$H$-torsor $\mathcal E_H$ lifts on $U_L=\mathbb A^1_L$ because the
obstruction to gluing
local lifts is a class in $H^2(U_L,\operatorname{ad}(\mathcal E_H)
\otimes_L\ker(L'\to L))$, which vanishes on this affine scheme. On
the puncture, the chosen frame lifts because its isomorphism torsor
is smooth affine and $L'((t))\to L((t))$ has square-zero kernel.
Theorem~\ref{thm:trait-descent} glues this lift to the standard
disk model using the lifted frame and $t^\lambda$.
The resulting lift has type $a$ and lies in the chosen bundle open.
It also satisfies the pole bound since the entire disk orbit of
$x_a$ does so on families. This proves formal smoothness, hence
smoothness by finite presentation. Its pullback to $A$ is smooth
over the trait. Remove the boundary of this locally closed subscheme
from $A$. On the resulting open it is closed. Its relative dimension
is locally constant, so we can remove the other dimension loci and
obtain a closed immersion $i:Z'_a\hookrightarrow A'$ through the
chosen special lift. The smooth morphism $Z'_a\to D$ has open image,
so $Z'_a$ meets the generic fiber as well.

\smallskip\noindent\emph{Extraordinary normalization.}
Work now on a geometric fiber, and put $h=\dim H$. Let $\mathcal P$
parametrize $H$-bundles on $C$ framed on the disk. On the stratum
of $Hg$ the source of $r$ is $[\mathcal P/S_g]$ and its target is
$BS_g$. Indeed, a punctured $H$-frame identifies the local model
with $g$ and glues the outside $H$-torsor to the trivial framed
$H$-torsor on the disk. Changing this identification acts by $S_g$.
Also $[\mathcal P/H(O)]=\Bun_H(C)$. Choose a full congruence
$K_c\subset H(O)$ contained in $S_g$. In a faithful matrix
realization conjugation by $g$ and by $g^{-1}$ has bounded
denominators. It follows both that such $K_c$ exists and that a
sufficiently deep true jet kernel of $S_g$ in $gJg^{-1}$ lies in
$K_c$. In this finite jet quotient, membership in $K_c$ is closed
by the matrix congruences. The subgroup is reduced since the
surjective jet projection pulls it back faithfully flatly to the
reduced congruence group $K_c$. It is smooth over the perfect fiber
field. This realizes $S_g/K_c$ as an ordinary smooth homogeneous
space of a finite-dimensional group.

The two projections from $[\mathcal P/K_c]$ to $[\mathcal P/S_g]$
and to $\Bun_H(C)$ are smooth with fibers $S_g/K_c$ and $H(O)/K_c$,
respectively. On $\mathbb P^1$, $H^2$ of the adjoint bundle vanishes,
and its degree is zero since the adjoint determinant is trivial.
Riemann--Roch gives $\dim\Bun_H(C)=-h$ on every component. Consequently
\[
 \dim[\mathcal P/S_g]
  =-h+\dim(H(O)/K_c)-\dim(S_g/K_c)=d_g-h.
\]
In particular $d_g$ is independent of the depth $c$ of the
congruence used in this computation. For the atlas $u:A\to\mathcal Z$
of relative dimension $n$, the test is $u^*\langle n\rangle
r^!\langle h\rangle$, with $u^*\langle n\rangle=u^!\langle-n\rangle$.
Extraordinary restriction
carries dualizing complexes to dualizing complexes. The orbit line
therefore pulls back first to
$\omega_{[\mathcal P/S_g]}\langle h-d_g\rangle$ and then to
$k\langle d_g-h+n\rangle$. This is the ordinary perverse line on the
smooth test stratum of dimension $d_g-h+n$. On the closed test for
type $a$, both the relative stratum dimension and $n$ are constant.
Thus the formula gives the same normalized degree on its two
geometric fibers.

\smallskip\noindent\emph{Boundary restrictions.}
We justify the exchange of ordinary stratum restriction with $r^!$
in order to test middle extensions. Write $LH$ for the loop group
of $H$, and $E_m$ for the inverse image of the pole bound in the
affine Grassmannian $\Gr_G$. In a punctured $H$-frame the local
and global presentations are
\[
              [E_m/LH],\qquad [(E_m\times\mathcal P)/LH].
\]
For descent, a punctured frame exists locally for the topology
generated by proper surjections and étale covers. Indeed, for each
label $b$ on the pole bound choose a lift $\lambda_b$ to $T$.
In an output frame allow the Schubert bound of $Jt^{-\lambda_b}J$.
The representative $x_b$ admits an integral input because
$x_bt^{-\lambda_b}=x_0$. The incidence of integral inputs is
closed in this projective Grassmannian bound,
since integrality in the changed lattice of $M$ is the vanishing of
finitely many negative coefficients. The union is a proper surjection
since it hits every geometric point by Lemma~\ref{lem:charts-orbits}.
On it the modified disk carries an integral $H$-torsor, which has a
frame étale locally at its center and then on the disk by smooth
lifting. On the puncture its changes of frame are exactly $LH$.
Disk gluing gives the second presentation with the same changes of
frame. The proper surjection and the étale frame covers are covers
for constructible descent by Theorem~\ref{thm:trait-descent}. Thus
both presentations compute the indicated categories, and evaluation
on the framed atlases detects isomorphisms.

On a finite Schubert bound of $\Gr_G$, the same coefficient equations
cut out $E_m$ as a closed subscheme. The locally closed type conditions
there are of finite presentation. For the other factors in the
action nerves, restrict $LH\to\Gr_H$ to finite Schubert bounds.
This disk-frame torsor has finite jet quotients. Successive
transitions are torsors under the vector kernels of jet reduction.
This gives
presentations of the nerve terms by finite-type bounds and smooth
jet projections on both geometric fibers. The finitely many stratum
inclusions on a bound descend to a common level. Their reduced
closures pull back from that level since the jet projections are
open and surjective. These are the admissible presentations for
Theorem~\ref{thm:gluing-inputs}.

In the two framed presentations the restriction map forgets $\mathcal P$.
For a locally closed stratum inclusion $v$, on each term of the two
action nerves this is a product projection. Ordinary restriction in
the first factor commutes with extraordinary pullback by that
projection. At finite stages the pullback is exterior product with
the dualizing complex of the second factor. The identity passes
through the smooth jet transitions and the closed inclusions of
bounds by smooth and proper base change. For $\mathcal P$ one takes
bounded bundle opens and the successive smooth torsors of disk
frames to finite order. On a bounded open one can choose a depth $e$
such that the endomorphism bundle of a faithful associated bundle
has no sections vanishing to order $e$ at $o$. A framed automorphism
then equals the identity. This gives smooth finite-level presentations
on the open. Stratum restriction is calculated on the nerve because
an action face
$(\gamma,x)\mapsto\gamma x$ is a projection after the change of
variables $(\gamma,x)\mapsto(\gamma,\gamma x)$, so the same product
identity applies to the face maps. Evaluating cartesian descent thus
gives $v_{\mathcal Z}^*r^!=r_v^!v^*$. The corresponding identity
for $v^!$ is functoriality of extraordinary pullback.

By Theorem~\ref{thm:gluing-inputs}, upper perverse bounds use $v^*$
and lower bounds use $v^!$. On each
stratum both are the degree bounds on a coefficient complex in the
dualizing normalization just computed, as one sees on the
classifying point and the disk frame tower. A chart meeting that
stratum detects these bounds because a coefficient pulled from a
point is detected at any geometric lift. Applying the two exchanges
gives exactness for the glued bounds. Applying them with the strict
boundary bounds characterizing intermediate extension proves the
assertion about each $I_b$. For $b=a$ the type locus is closed on
$A'$, so its test is $i_*k\langle d_g-h+n\rangle$ on each fiber,
with $Hg$ of type $a$.
\end{proof}

\begin{lemma}\label{lem:charts-vacuum}
For the split homogeneous model and the open of
Lemma~\ref{lem:charts-orbits}, let $D$ be the strict localization
at a geometric closed point and take $\ell$ invertible on $D$.
Let $a\in\valmon$, let $V$ be a
finite-dimensional $\dualG$-module and let $j\in\mathbb Z$.
Take a one-pole test $i:Z'_a\hookrightarrow A'$ as in
Lemma~\ref{lem:charts-detector}, on a pole bound containing the
vacuum incidence for $T_V$. Then the normalized tests of $F_V$ on
the two geometric fibers of $A'$ are the fibers of a universally
locally acyclic complex on $A'$. On each component of $Z'_{a,\bar s}$
the multiplicity of its closed perverse line in the $j$-th perverse
cohomology is at least the generic multiplicity of $I_a$ in
$\pH^j F_V$.
\end{lemma}

\begin{proof}
We realize the chart complex as a proper image, prove local acyclicity
in an input frame, and apply nearby cycles in an output frame.

\smallskip\noindent\emph{The projective correspondence.}
By Theorem~\ref{thm:satake} and complete reducibility it suffices to
treat a single irreducible $V$. Start with an everywhere regular
reduction, that is, a bundle in $\Bun_H(C_D)$. Modify its induced
$G$-bundle at $o$ through the Schubert bound for $T_V$ and keep the
reduction on $U$. In an input frame this is the Schubert bundle
over $\Bun_H(C_D)$. In an output frame the modification belongs to
the inverse relative double coset. Its input section is required to
extend over the disk. Over a framed Schubert chart the change of
lattice and its inverse have bounded denominators in the fixed
linear representation. After clearing that bound the extension
condition is the vanishing of finitely many negative coefficients
in $M$. The equations of $X$ then hold over the disk since they hold
on the puncture and $t$ is a nonzerodivisor. The extension, when it
exists, is unique. Thus over $A'$ the source is a closed incidence
in the relative projective Schubert scheme of the output bundle.
For a scheme realization, put the bounded lattices of the faithful
representation in the ordinary relative Grassmannian between
$t^c$ and $t^{-c}$ times the output lattice, for a sufficiently
large $c$. Extension of the punctured reduction to $G$ is a
closed condition there, by the same coefficient test in the affine
$\mathrm{GL}_N/G$-bundle. The Schubert bound is closed in the resulting
lattice space. The output map $f$ is therefore representable and
proper with a finite-presentation scheme as source on the test.
Choosing $m$ large enough bounds the images of all
integral inputs, by the same denominator estimate. The output bundle
open and the chart are then restrictions of the full proper
correspondence by base change.

\smallskip\noindent\emph{The coefficient on the source.}
The input stack $\Bun_H(C_D)$ is smooth over $D$, since degree-two
cohomology of an adjoint bundle on the curve vanishes. On the fixed
Schubert bound, bounded lattice denominators make a sufficiently
deep congruence subgroup act trivially. The equivariance of the
intersection motive is realized on this finite jet quotient, as in
the construction of Theorem~\ref{thm:integral-schubert}
\cite[proof of Lemma~2.18]{RS}. Frame the induced bundle to that
depth. This frame torsor is smooth. In these frames the coefficient
is the exterior product of the
Schubert complex of Lemma~\ref{lem:charts-schubert} and the
normalized constant on a smooth input presentation. It is
universally locally acyclic over $D$ by smooth pullback, as is its
pullback to the output atlas. This property descends along the
smooth frame torsors. The vacuum stratum has $d_1=0$, so the
normalization in Lemma~\ref{lem:charts-detector} gives
$k\langle-h\rangle$ on $\Bun_H(C)$ in each geometric fiber,
with $h=\dim H$. If the open Schubert orbit has dimension $e$ and
the output atlas has smooth relative dimension $n$, the perverse
line on the dense source locus is $k\langle e-h+n\rangle$, in its
ordinary geometric dimension. Modification preserves the outside
reduction, so disk gluing identifies the global diagram with the
base change of the local Hecke diagram along the output restriction.
Extraordinary pullback commutes with the proper output pushforward
in this square. Together with the input product this identifies the two
ordinary fibers of the direct image $K$ with the normalized tests
of $T_V\star\vac$. Properness of $f$ gives universal local
acyclicity of $K$. The same construction on a bounded output atlas
over $S[1/\ell]$ uses smooth pullback and proper pushforward of
the same integral Schubert realization, so it gives a universally
locally acyclic complex there as well. On the strict trait we fix
the balanced twists for its geometric fibers.

On either geometric fiber the source coefficient is an intersection
complex on each component. This can be checked in the framed
product, where the smooth base carries its perverse line and the
Schubert factor carries its intersection complex. The line on the
dense smooth locus descends with its constant equivariant structure.
The map $f$ is projective by the lattice realization above.
Theorem~\ref{thm:projective-splitting} therefore gives semisimple
perverse cohomology on the geometric charts. In characteristic zero
we use the comparison with the complex fiber. In positive
characteristic the chart, its projective correspondence and the
normalized Schubert input descend to a finite residue extension,
where the intersection complex is pure. Thus on these charts the
perverse multiplicities also count direct summands.

\smallskip\noindent\emph{Specialization of the closed line.}
Put $d=\dim(Z'_a/D)$. Smoothness of $Z'_a$ and properness of $i$
make $i_*k\langle d\rangle$ universally locally acyclic as well.
After base change to the rank-one valuation ring used in
Theorem~\ref{thm:hs}, its comparison and perverse exactness give
\[
  R\Psi(\pH^j K_{\bar\eta})\simeq\pH^j K_{\bar s},
  \qquad
  R\Psi(i_{\bar\eta,*}k\langle d\rangle)
       \simeq i_{\bar s,*}k\langle d\rangle .
\]
On a finite union of charts meeting every stratum, the normalized
test is exact and conservative on the perverse heart, by the stratum
tests in Lemma~\ref{lem:charts-detector}. A strict chain of
subobjects of $\pH^j F_V$ gives a strict chain in the finite-length
perverse cohomology of its constructible test. Thus the local
multiplicity can be computed with a finite composition series.
On a finite orbit bound each simple perverse object is the middle
extension of a simple coefficient on one open orbit of its support.
Indeed, simplicity excludes any subobject or quotient on the
boundary, and middle extension from the disjoint open orbits is
additive. Equivariant descent of a local system on the classifying
point factors through the component group of its stabilizer. By
Lemma~\ref{lem:charts-orbits} that group is trivial, so the local
simple objects are precisely the $I_b$ on the bound.
Each generic occurrence of $I_a$ gives the full closed line on $A'$
by Lemma~\ref{lem:charts-detector}. Apply $R\Psi$ to the resulting perverse
filtration. Each such factor contributes one
copy on every component of the smooth special stratum. All other
factors contribute nonnegative multiplicities. For split inclusions
the same conclusion holds for actual summands by applying $R\Psi$
to the inclusion and its retraction.

To read the special multiplicity back on the local quotient, use
the two strict boundary bounds in Lemma~\ref{lem:charts-detector}.
An $I_b$ with $b\ne a$ restricts on the chart to the middle
extension from the smooth preimage of type $b$. Its simple summands
are the middle extensions from the irreducible components of that
preimage and have no factor supported on the closed type-$a$ stratum.
Consequently each local $I_a$ contributes precisely once on each
chosen component, giving the asserted lower bound in degree $j$.
\end{proof}

\begin{proposition}\label{prop:charts}
For the model of Proposition~\ref{prop:generated} there is one arithmetic open on which the orbit labels, connected stabilizers and normalized one-pole tests exist simultaneously for all labels. On the finite-type smooth one-pole tests, the proper vacuum convolution has a universally locally acyclic model. After isolating a given orbit as a smooth relatively closed stratum, its generic perverse multiplicity is a lower bound for its corresponding special multiplicity. This comparison holds for every label, kernel and perverse degree.
\end{proposition}

\begin{proof}
Take the compositum of the fixed field of adapted data in
Proposition~\ref{prop:generated} and the field of definition of the
finite data in Lemma~\ref{lem:charts-orbits}. Intersect the inverse
image of the arithmetic open of Proposition~\ref{prop:generated}
with the open constructed in that lemma. To work on strict traits
of the original model, remove downstairs the images of the excluded
places upstairs and the primes of the discriminant of this fixed
extension. The latter removal makes the base change finite étale,
so every geometric strict localization on the resulting open lifts
to it. This gives a single finite exceptional set before the choice
of an orbit, a kernel, or a coefficient prime.

On this open Lemma~\ref{lem:charts-orbits} gives the geometric
labels and connected true stabilizers. For each label,
Lemma~\ref{lem:charts-detector} constructs the smooth test and
identifies its closed perverse line with the normalized local
line. For each kernel the integral construction of
Lemma~\ref{lem:charts-schubert} applies at every place where $\ell$
is invertible. At a place of residue characteristic $p_0$ this
allows every $\ell\ne p_0$ on the same arithmetic open.
Lemma~\ref{lem:charts-vacuum} then gives the proper
universally locally acyclic model and the lower bound in each
perverse degree. The pole bounds, jet depths, and opens of the
scheme atlases in these constructions are chosen over the given
base. Extending a finite residue field leaves its geometric fiber
the same, so the exceptional set also works in every residue degree.
\end{proof}

\section{Frobenius on the vacuum Hom spaces}\label{sec:06-weights}

We use the input framing from the proof of Proposition~\ref{prop:generated}
for split data over $\mathbb F_q$. We compute geometric Frobenius on maps between
two vacuum translates by imposing the arc condition at both ends of a
modification. Write $J_H=H(O)$ and $\Gr_M=M(F)/M(O)$ for $M=H,G$. The
torus $R=\mathbb G_m$ acts by rotation of the disk, $t\mapsto zt$.
We write $H_L^*(Z,A)$ for ordinary geometric $L$-equivariant
hypercohomology, with its Weil action when the data descend to the finite
field.

\begin{theorem}\label{thm:schubert-weights}
On split Schubert varieties with characteristic-zero \'etale coefficients the normalized intersection complexes have the parity and Tate stalks of the Schubert stratification. The decomposition and Frobenius semisimplicity theorems for the indicated proper Demazure convolution maps realize the intersection complexes as arithmetic summands. Equivariant localization after inverting the nontrivial torus characters identifies the localized cohomology with the cohomology of the fixed-point locus, in the extraordinary version for cohomology with support.
\end{theorem}

The Schubert stalks and the arithmetic summands for the Demazure maps
are given by de Cataldo, Haines and Li
\cite[Theorems~2.1.2 and~2.2.1, \S6.2]{DCHL}. For an
extraordinary restriction the localization map is the counit from the
fixed locus \cite[\S4.1, (4.1.1)]{Gi}.

In a frame at the input arc $H$, the modification $gJ$ has output $Hg$.
It extends to an arc precisely when, locally on the base, $g=hu$ with
$h\in H(F)$ and $u\in J$. Indeed, an integral output lifts to a disk
frame $u$ by smoothness of $G\to X$, first at the origin and then on
successive jets. The ambiguity in the representative $h$ of $gJ$ is
right multiplication by $J_H$. On a bounded Schubert variety the arc
condition is closed. It is the vanishing of the finitely many possible
negative coefficients of generators of the affine coordinate ring of $X$
evaluated at $Hg$. Thus the incidence at this input is the intersection
with $\Gr_H$, projective on each bound. We use reduced supports.

\begin{lemma}\label{lem:weights-restriction}
Let $H\subset G$ be split connected reductive groups over $\mathbb F_q$
with $H$ closed, $H\backslash G$ affine and compatible split maximal
tori $T_H\subset T_G$. Fix a coefficient prime $\ell\nmid q$ and a
half Tate twist. Let $P\subset\Gr_G$ be a spherical Schubert
closure of dimension $d$, let $i:Y=\Gr_H\cap P\hookrightarrow P$ be the
closed inclusion, and let $E=\IC_P$ have its split normalization
$k[d](d/2)$ on the open orbit and its natural rotation equivariance.
Put $D=T_H\times R$. Then the following hold.
\begin{enumerate}[label=(\roman*)]
\item For $L=T_H$ and for $L=D$, the module $H_L^*(Y,i^!E)$ is free
over $H^*(BL,k)$ and vanishes in degrees incongruent to $d$ modulo $2$.
\item The counit induces a Frobenius-equivariant injection
\[
 H_D^*(Y,i^!E)\ \hookrightarrow\ H_D^*(P,E).
\]
\end{enumerate}
\end{lemma}

Rotation isolates the fixed points that lie in $\Gr_H$ even when $H$
has smaller rank than $G$.

\begin{proof}
We prove freeness by filtering $Y$ by Iwahori cells. We then identify
the components of the ambient fixed locus that meet $Y$ and apply
localization to the counit.

\emph{Freeness on the restricted support.}
Choose compatible split Borels for $T_H\subset T_G$. A regular chamber
cocharacter of $H$ defines a parabolic of $G$ containing the positive
root groups of $H$ in its unipotent radical. A split Borel containing
$T_G$ in the Levi, together with the unipotent radical, gives the
desired Borel of $G$. The corresponding Iwahori subgroups, obtained
by evaluation at zero, satisfy $I_H\subset I_G$.
The $I_H$-orbit of $t^\nu$, for $\nu\in X_*(T_H)$, lies in the
$I_G$-orbit with the same coweight. Distinct such coweights label
distinct ambient cells. Thus every nonempty intersection of a cell $C$
of $P$ with $Y$ is a single $I_H$-cell $C'$. These cells are split
affine spaces stable under $D$ \cite[Lemma~6.3.1(i)]{Gi}.

On $C$ the ordinary restriction of $E$ has geometrically constant
cohomology sheaves by Iwahori equivariance and the root-coordinate
section of the orbit map. By Theorem~\ref{thm:schubert-weights} the
stalks before the shift by $d$ are even. Since $E$ is Verdier
self-dual, its extraordinary restriction to $C$ has the same parity
$d$ and geometrically constant cohomology sheaves. Duality on the
smooth cell contributes the even shift $[2\dim C]$. For $C'$ nonempty,
put $c=\dim C-\dim C'$. On lisse coefficients the extraordinary
restriction from $C$ to $C'$ is ordinary restriction followed by
$[-2c](-c)$, by duality on the two smooth cells. Transitivity of
extraordinary pullback and the cohomology filtration give the same
parity on $C'$ for $(C'\hookrightarrow Y)^!i^!E$.

Write $A$ for this last coefficient and $S_L=H^*(BL,k)$. The ordinary
cohomology of $C'$ with constant coefficients is $k$ in degree zero,
so $H^*(C',A)$ has parity $d$. For either torus $L$ the Borel spectral
sequence has second page
\[
 H^u(BL,k)\otimes H^v(C',A)\ \Longrightarrow\ H_L^{u+v}(C',A).
\]
The coefficient system on $BL$ is geometrically constant since $L$ is
connected. The polynomial ring $S_L$ has generators in degree two,
so all differentials vanish by total parity. Lift a homogeneous basis
of $H^*(C',A)$ along the edge map. The lifts freely generate over
$S_L$ since they give the displayed tensor product on the associated
graded and the filtration is finite in each degree. Order the finitely
many $I_H$-cells so that their partial unions are closed. Take
extraordinary restriction to each partial union. The closed-open
triangle then has the extraordinary
coefficient on the preceding union and the coefficient $A$ on the new
open cell. Common parity gives a short exact sequence on equivariant
cohomology in each degree. Its quotient is the free cell module, so
the graded module sequence splits. Induction proves (i).

\emph{The counit before localization.}
The $T_H$-fixed geometric points of $\Gr_H$ are the $t^\nu$. Indeed,
the root coordinates of an $H$-cell have nonzero $T_H$-weights. These
points are also rotation fixed. Each $t^\nu$ in $Y$ is an isolated
reduced component of $P^D$. To see this, put $\mathfrak g=\operatorname{Lie}(G)$.
Left infinitesimal changes of frame at $t^\nu$ give the ambient tangent
quotient
\[
 \mathfrak g((t))\big/\operatorname{Ad}_{t^\nu}\mathfrak g[[t]] .
\]
Rotation changes $t^\nu$ by a constant factor $\nu(z)$ on the right.
An ambient root mode $x_\alpha t^n$ in left coordinates therefore has
$D$-character $(\alpha|_{T_H},n)$. For a root of the centralizer
$Z_G(T_H)$ we have $\langle\alpha,\nu\rangle=0$, so its mode of
rotation weight zero belongs to the denominator. The constant toral
modes belong to the denominator as well. Thus the tangent space of $P^D$
at $t^\nu$ is zero. Its finite-type local ring is a field by
Nakayama's lemma. It follows that $Y^D$ is an open and closed union
of point components of $P^D$.

Apply the extraordinary localization of Theorem~\ref{thm:schubert-weights}
to $Y$ and $P$ over the fraction field of $S_D$. By transitivity of
extraordinary pullback the localized counit is the inclusion of the
summands of the fixed-locus cohomology indexed by $Y^D$. Its kernel
before localization is therefore torsion. Part (i) makes the source
torsion-free, and the original counit is defined over $\mathbb F_q$.
\end{proof}

\begin{proposition}\label{prop:vacuum-weights}
For compatible split maximal tori of $H\subset G$ over a finite field of order $q$, take split Satake kernels with their balanced Weil structures and trivial Weil action on their representation multiplicities. On every geometric $\Hom^j(F_U,F_V)$ Frobenius acts by $q^{j/2}$ times the identity.
\end{proposition}

A filtration by Tate lines of a single weight can carry a Frobenius
Jordan block. The injection of Lemma~\ref{lem:weights-restriction}
allows us to determine the operator from a projective resolution.

\begin{proof}
We identify the mapping complex on the two-arc incidence. We then
compute Frobenius on the ambient intersection cohomology using a
projective resolution, apply the counit injection and forget rotation.

\emph{The coefficient of a map into the vacuum.}
Put $W=V^\vee\otimes U$. With the chosen half twist the normalized
split Satake category carries its tensor maps over $\mathbb F_q$
\cite[Theorem~5.2.9 and Remark~5.5.15]{Zhu}. The evaluation and
coevaluation of Theorem~\ref{thm:satake} thus identify the geometric
mapping complexes with Frobenius
\[
 \mathrm R\Hom(F_U,F_V)\simeq \mathrm R\Hom(F_W,\vac).
\]
Decompose $T_W$ into its balanced Schubert intersection complexes
tensored with their representation multiplicities. Fix one such
complex $E$ and use $P,Y,i,d,D$ as in Lemma~\ref{lem:weights-restriction}.

On this bound let $v$ be the output map with integral input. In an
output frame the integral-input condition is closed in the inverse
Schubert bound, so $v$ is proper. Write $a$ for the closed arc
inclusion in the output window, $b$ for its pullback and $v_0$ for
the base change of $v$. Proper adjunction and
$v^!a_*\simeq b_*v_0^!$ put the target dualizing complex on the
incidence with both ends integral. The input dualizing complex is the
unit for the extraordinary tensor product. The poles of $g$ and
$g^{-1}$ are bounded on $P$ in a faithful representation. In an
equivariant affine embedding of $X$ this bounds the jet of the input
needed to test integrality of the output. Choose $N$ at least this
large and deep enough that the $N$-th congruence subgroup acts
trivially on $P$. Let $X_N$ be the smooth arc jet scheme of dimension $e$,
$b_N:Z_N\hookrightarrow X_N\times P$ the two-arc incidence there,
and $\pi:X_N\times P\to P$ the projection. In this frame the
adjunction gives
\[
 \begin{aligned}
 \mathrm R\Hom(E\star\vac,\vac)
 &\simeq \mathrm R\Hom_{J,\,X_N\times P}(\pi^!E,(b_N)_*\omega_{Z_N})\\
 &\simeq \mathrm R\Gamma_J\bigl(Z_N,\mathbb D_{Z_N}(b_N^*\pi^*E)\bigr)
          \langle-2e\rangle .
 \end{aligned}
\]
The second line uses ordinary Verdier duality and the smooth pullback
$\pi^!E=\pi^*E\langle2e\rangle$ \cite[Proposition~8.3.1, (8.11)]{BZSV}.
Write $G_N,H_N$ for the $N$-jet groups and $\rho_N:J\to G_N$ for
reduction. Smooth lifting identifies
$X_N$ with $H_N\backslash G_N$. A local section of $G_N\to X_N$
trivializes $Z_N$ with fiber $Y$ and identifies $b_N^*\pi^*E$ with
the pullback of $i^*E$ by equivariance. Its dual restricts to
$(\mathbb D_Y i^*E)\langle2e\rangle$ on the fiber, canceling the
displayed shift. The stabilizer in $J$ of the constant jet is
$L_N=\rho_N^{-1}(H_N)$. Descent along this orbit identifies the
mapping complex with $\mathrm R\Gamma_{L_N}(Y,A)$ for
$A=\mathbb D_Y i^*E$.

The coefficient $A$ descends to $H_N$. Indeed, the action on $P$
factors through $G_N$, and the normalized constant Weil line on the
open orbit gives $E$ by $G_N$-equivariant intermediate extension.
The kernels of $L_N\to H_N$ and $J_H\to H_N$ are the depth-$N$
congruence groups of $G$ and $H$, respectively. At each higher jet
level the quotient of either kernel is a successive extension of
vector groups. Its powers are affine spaces, so its classifying stack
has the cohomology of a point by descent on the nerve. These classifying
stacks are the fibers of the maps of quotient stacks to $[Y/H_N]$.
Inflation with coefficient $A$ is thus an isomorphism on cohomology
at every level. Compatibility with further reduction yields the
Weil isomorphisms
\[
 \mathrm R\Gamma_{L_N}(Y,A)
 \ \xleftarrow{\ \sim\ }\ \mathrm R\Gamma_{H_N}(Y,A)
 \ \xrightarrow{\ \sim\ }\ \mathrm R\Gamma_{J_H}(Y,A).
\]
Together with orbit descent, these recover the homogeneous formula
of \cite[Example~8.4.1, (8.15)]{BZSV}
\[
 \mathrm R\Hom(E\star\vac,\vac)
 \simeq \mathrm R\Gamma_{J_H}(Y,\mathbb D_Y i^*E)
 \simeq \mathrm R\Gamma_{J_H}(Y,i^!E).
\]
The last equality uses self-duality in the balanced normalization.
The determinant character on $\operatorname{Lie}(G)/\operatorname{Lie}(H)$ is
trivial since the two adjoint determinants are trivial. Thus the
invariant volume contributes the trivial Weil line. The entire
calculation uses maps over $\mathbb F_q$. Rotation preserves the two
arc conditions and fixes the constant arc, giving equivariance by
$J_H\rtimes R$ when rotation is retained.

\emph{The intersection complex as a Weil summand.}
Choose the minimal-length coset representative of the dense Iwahori
cell of $P$ in the extended affine Weyl group. Its reduced word,
with its length-zero factor, gives a split Demazure resolution
$\widetilde P\to P$. Its minimal parahorics and Iwahori are rotation stable.
The resolution is $D$-equivariant and is a tower of smooth projective
line fibrations. For $r=\dim D$ take the split $D$-torsor
\[
 U_m=(\mathbb A^{m+1}\setminus\{0\})^r
      \longrightarrow B_m=(\mathbb P^m)^r .
\]
Form the associated map $f_m:\widetilde P_m\to P_m$ over $B_m$ and
let $E_m$ be the descent of $E$ to $P_m$. Locally on $B_m$ this
coefficient is pulled back from $P$. It is the intersection complex
on $P_m$ with open normalization $k\langle d\rangle$. The source
$\widetilde P_m$ is smooth of dimension $n=d+mr$. Each projective
line fibration in its tower has a relatively ample anticanonical
line, so $\widetilde P_m$ is projective over $\mathbb F_q$. The
closed graph of $f_m$ in $\widetilde P_m\times P_m$ thus exhibits $f_m$
as a projective morphism.

Put $K_m=\mathrm R(f_m)_*k\langle n\rangle$. The input is pure
perverse. By Theorem~\ref{thm:projective-splitting}, $\pH^0 K_m$
is geometrically semisimple and a relatively ample class gives the
relative hard Lefschetz isomorphisms \cite[5.3.8, 5.4.5 and
5.4.10]{BBD}. Choosing the class over $\mathbb F_q$, the Lefschetz
splitting makes $\pH^0 K_m$ a Weil direct summand of $K_m$
\cite[Theorem~1]{VdB}.

The birational map $f_m$ is an isomorphism on a dense smooth open
of $P_m$, on which $\pH^0 K_m$ restricts to the rank-one Weil
sheaf $k\langle n\rangle$. Hence its geometric semisimple
decomposition has one full-support constituent of multiplicity one,
and every other constituent is supported on the complement. There
are no morphisms between these two parts, so projection along the
boundary summands is canonical. Frobenius preserves both support
conditions and hence fixes the projector. Its image is the
intermediate extension of that same Weil line, namely
$E_m\langle mr\rangle$. Applying $\langle-mr\rangle$ and taking
cohomology realizes $H^j(P_m,E_m)$ as a Weil direct summand of
\[
 H^{j+d}(\widetilde P_m,k)(d/2).
\]

\emph{Scalar Frobenius on the projective bound.}
For each projective line fibration $f$ in the tower over $B_m$, let
$T_f$ be its relative tangent line. The classes $1$ and
$\tfrac12 c_1(T_f)$ give a Weil isomorphism
\[
 k\oplus k[-2](-1)\ \xrightarrow{\ \sim\ }\ \mathrm Rf_*k .
\]
The relative tangent line has degree two on each geometric projective line,
so proper base change verifies the isomorphism on all fibers.
The powers of the hyperplane class give
$H^{2s}(\mathbb P^m,k)=k(-s)$ for $0\leq s\leq m$. Taking products
on $B_m$ and iterating up the tower gives a sum of copies of $k(-s)$
in every degree $2s$ of $\widetilde P_m$ and zero in odd degrees.
Consequently Frobenius on the displayed
summand in degree $j$ acts by
$q^{(j+d)/2}q^{-d/2}=q^{j/2}$ whenever it is nonzero.
For $2m\geq j+d$ this model computes $H_D^j(P,E)$. Indeed the
fiber $U_m$ over the quotient has $H^0=k$ and zero geometric
cohomology in degrees $1,\ldots,2m$. Since $E$ has cohomology in
degrees $\geq-d$, the Leray spectral sequence gives the asserted
isomorphism in degree $j$. The Frobenius-equivariant
injection of Lemma~\ref{lem:weights-restriction} now gives the same
scalar on $H_D^j(Y,i^!E)$.

\emph{Descent to the unrotated arc group.}
Each additional congruence kernel in the jet tower has a filtration
by vector groups. At finite level the quotient of the jet group by
the constant $H$ is an iterated affine bundle with cohomology $k$.
Restriction to constant loops thus gives an isomorphism on cohomology
with the pulled-back coefficient. This also holds with rotation,
which preserves the congruence kernels and commutes with constant loops.
To pass from $H\times R$ to $D$, factor restriction through
$B_H\times R$, where $B_H$ is the chosen Borel of $H$. For the
flag bundle $p:[Y/(B_H\times R)]\to[Y/(H\times R)]$ with fiber
$H/B_H$ of dimension $b_0$, let $\mathcal L$ be its relatively ample
anticanonical line. For $x\in H_{H\times R}^*(Y,i^!E)$ the projection
formula gives
\[
 p_*\bigl(c_1(\mathcal L)^{b_0}\smile p^*x\bigr)
   =\deg_{H/B_H}\bigl(c_1(\mathcal L|_{H/B_H})^{b_0}\bigr)\,x .
\]
The degree is positive and invertible in $k$, and the trace cancels
the twist of the Chern class power. Restriction further to
$T_H\times R$ has the unipotent radical of $B_H$ as fiber.
This gives a Weil injection from $H_{J_H\rtimes R}^*(Y,i^!E)$
to $H_D^*(Y,i^!E)$. The same flag argument without $R$ and
Lemma~\ref{lem:weights-restriction}(i) give parity $d$ for
$H_{J_H}^*(Y,i^!E)$.

Finally the Borel spectral sequence over $BR$ has second page
\[
 H^\alpha(BR,k)\otimes H_{J_H}^\beta(Y,i^!E)
 \ \Longrightarrow\ H_{J_H\rtimes R}^{\alpha+\beta}(Y,i^!E).
\]
The rotation torus is connected and the fiber has a single parity, so
the coefficients are geometrically constant and the sequence degenerates.
Lifting a homogeneous basis along the edge map gives freeness over
$H^*(BR,k)=k[h]$ by the finite filtration in each degree. The generator
$h$ spans $H^2(BR,k)=k(-1)$. Restriction identifies the quotient by $h$ with
$H_{J_H}^*(Y,i^!E)$ and commutes with Frobenius. The flag injection
therefore gives the scalar on the rotated groups, and the edge map
gives it on the unrotated groups that compute maps into $\vac$.
Each such group enters $\Hom^j(F_U,F_V)$ tensored with the dual of
its trivial Weil multiplicity in $T_W$. Their direct sum has
Frobenius $q^{j/2}$ times the identity.
\end{proof}

\section{Uniform multiplicities and geometric generation}\label{sec:07-multiplicities}

We retain the orbit lines and the perverse normalization of
Section~\ref{sec:02-notation}. A closed stratum on a one-pole chart detects
the multiplicity of one orbit. The endomorphism algebra of a vacuum
translate controls the sum of these multiplicities over all orbits and
all degrees. We take perverse cohomology and intermediate extensions
in the ambient sheaf category on a bounded stage.

\begin{lemma}\label{lem:multiplicities-projectors}
Let \(L\) be an equivariant constructible complex supported on a bounded
stage with finitely many orbits and connected stabilizer jets over a
geometric ground field. In the Weil category take \(L\) and each stratum
over the same finite field. Suppose a finite family of perverse-exact
normalized one-pole tests detects perverse bounds and
commutes with star and shriek restriction and closed pushforward for
unions of strata. Let \(\xi:L\to L[2](1)\) be a morphism in the chosen
category, omitting the twist in Betti theory. Suppose that on the
geometric tests the perverse cohomology sheaves of
\(L\) are semisimple and
\(\xi^i:\pH^{-i}L\to\pH^iL(i)\) induces an isomorphism for every
\(i>0\). Then \(L\) splits into its perverse degrees and, for each
\(j\in\mathbb Z\), \(\pH^j L\) splits into the middle extensions of
its multiplicity spaces on the orbits, in the chosen category.
\end{lemma}

For a proper convolution, a relatively ample class on the local
correspondence supplies the map used to split the degrees.

\begin{proof}
The tests detect bounded perverse amplitude and the isomorphisms
induced by \(\xi\). The Lefschetz criterion of
Theorem~\ref{thm:projective-splitting} applied to this local operator
splits \(L\) into its shifted perverse cohomologies. It applies with
the Tate autoequivalence when \(\xi\) is a Weil map
\cite[Theorem~1]{VdB}.

For \(P=\pH^jL\) and a closed union \(i:D\hookrightarrow Y\) of orbits
in the stage \(Y\), form
\[
 \pH^0(i_*i^!P)\longrightarrow P\longrightarrow\pH^0(i_*i^*P).
\]
These are the maximal subobject and quotient supported on \(D\).
Their composite is an isomorphism on the tests by semisimplicity,
and hence on \(Y\). Its inverse gives a projector on \(P\).
For each orbit take the difference of the projectors for its closure
and its boundary. On a test a simple summand is selected precisely
when its dense stratum lies over that orbit. Indeed its restrictions
have lisse cohomology along the smooth stratum components, as they are
summands of restrictions of the normalized local sheaf. These differences
are therefore orthogonal and sum to the identity, as can be checked by
the exact conservative tests on the heart. Each image has no subobject
or quotient on its boundary, so it is the middle extension of its open
coefficient. Connectedness makes this coefficient geometrically constant.
Over a finite field the truncations, ample-class maps and support maps
above are Weil maps. Inverting them where they are isomorphisms leaves
the induced Frobenius on each multiplicity space.
\end{proof}

\begin{lemma}\label{lem:multiplicities-endomorphisms}
Let \(L\) be an object of the geometric local category over an
algebraically closed coefficient field \(k\). For \(a\in\valmon\)
and \(j\in\mathbb Z\), let \(m(a,j)\) be nonnegative integers of
finite support. Suppose that
\[
 L\simeq\bigoplus_{a,j} I_a[-j]^{\oplus m(a,j)} .
\]
Then the quotient of \(\End^0(L)\) by its
Jacobson radical is isomorphic to
\[
 \prod_{m(a,j)>0}\operatorname{Mat}_{m(a,j)}(k).
\]
Every retract of \(L\) is a direct sum of copies of the indicated shifted
intersection complexes.
\end{lemma}

In particular, the algebra determines the sum of the sizes of its matrix
factors even when an isomorphism of algebras carries no orbit labels.

\begin{proof}
A map from \(I_a[-j]\) to \(I_c[-i]\) vanishes for \(j<i\) by the
perverse \(t\)-structure. For \(i=j\) it is a map in the heart from
\(I_a\) to \(I_c\). These objects are simple, and the endomorphisms
of each are the scalars on its open line.
Order the summands by degree. The strictly triangular blocks form a
nilpotent ideal, and the diagonal quotient is the displayed product.
This identifies the ideal with the radical.

Let \(e\) be an idempotent. Choose bases on the multiplicity spaces
that diagonalize its image in the quotient, and let \(d\) be the
corresponding diagonal projector on \(L\). The element
\(u=ed+(1-e)(1-d)\) is the identity modulo the radical, so is
invertible. The equality \(eu=ud\) identifies the two images.
\end{proof}

Write \(\Psi\) for geometric nearby cycles on the valuation traits of
Theorem~\ref{thm:hs}. We use the following exterior-product formula
\cite[Theorem~1.7 and Corollary~4.2(iv)]{HS}.

\begin{theorem}[Hansen--Scholze]\label{thm:cycles-product}
Let $S$ be the spectrum of a rank-one valuation ring with algebraically closed fraction field, and let $Y_1,Y_2$ be separated schemes of finite presentation over $S$. For constructible rational-adic generic-fiber complexes $A_1,A_2$ with invertible coefficient prime, the canonical map from the exterior product of their universally locally acyclic extensions to the universally locally acyclic extension of $A_1\boxtimes A_2$ is an isomorphism on $Y_1\times_S Y_2$. On restriction to the special fiber this identifies $\Psi A_1\boxtimes\Psi A_2$ with $\Psi(A_1\boxtimes A_2)$.
\end{theorem}

The special-fiber isomorphism compares the coefficient on the
modification correspondence before proper pushforward.

\begin{theorem}\label{thm:uniform}
Let $H\subset G$ be a split integral model as above, with $X$ smooth affine and with spherical geometric generic fiber and connected open Borel stabilizer. Choose the adapted torus quotient in characteristic zero, after a finite number-field extension if necessary. There is a finite exceptional set of places of the original model, independent of $a,b,V,j,\ell$ and of the residue degree, with the following properties at every remaining geometric finite fiber and every invertible $\ell$.
\begin{enumerate}
\item For all $a,b\in\valmon$, all finite-dimensional $V$ and every $j\in\mathbb Z$, the multiplicity of $I_a$ in $\pH^j(T_V\star I_b)$ equals the corresponding Betti multiplicity.
\item Every orbit intersection complex is a shifted direct summand of a single vacuum translate. The vacuum translates thickly generate $\Cb(X)$ and generate its Ind-completion under stable colimits.
\item For split rational open Cartan data and compatible split maximal tori, the Weil multiplicity space with the balanced normalization is trivial. With the unbalanced degree-$j$ convention its geometric Frobenius is $q^{j/2}$ times the identity over a field of order $q$.
\end{enumerate}
\end{theorem}

The input \(b=0\) gives the vacuum multiplicities. To pass to a general
input \(I_b\), we use a vacuum translate containing \(I_b\) and follow
its intersection complex on the whole one-pole chart.

\begin{proof}
We first compare vacuum multiplicities using their fieldwise
decompositions. Nearby cycles of the orbit intersection complexes
then give the comparison for every Hecke input. Occurrence in a vacuum
translate gives generation, and a common split summand identifies the
Frobenius operator on each multiplicity space.

\emph{A single exceptional set.}
Take a finite extension of the original number field defining the chosen
open point, adapted torus quotient and compatible split torus data.
Fix its embedding in \(\mathbb C\) for the Betti comparison. Spread
the open point with its smooth connected Borel stabilizer and a closed
equivariant linear embedding of \(X\). Shrink once so that every
generically nonzero torus weight component of \(x_0\) in this embedding
stays nonzero.
On the normalization of the original base in this extension intersect
the opens of Propositions~\ref{prop:generated} and~\ref{prop:charts}.
We may intersect also with the open of Proposition~\ref{prop:charts}
for the diagonal inclusion \(G\subset G\times G\), which we use for the
Schubert kernels. Remove downstairs the images of the finitely many
excluded places upstairs and the places above the ramified rational
primes of the extension field. For each remaining place \(v\), every
place \(w\) above it belongs to the chosen open and is unramified over
its rational prime. An embedding of
\(\kappa(w)\) in \(\overline{\kappa(v)}\) identifies the two geometric
special fibers, including the orbit labels transported by the chosen
torus data. The same algebraic closure serves for every finite
extension of \(\kappa(v)\).

Fix any such \(w\) and any \(\ell\) invertible there, and put
\(k=\overline{\mathbb Q}_{\ell}\). Extend the valuation of the strict
localization at \(w\) to an algebraic closure of its fraction field.
Write \(S\) for the spectrum of the resulting rank-one valuation ring
and \(\eta,s\) for its generic and closed points. Its residue field is
\(\overline{\kappa(w)}\). We take \(\Psi\) over this \(S\).
The separated finite-type scheme charts over the strict localization
remain of finite presentation over \(S\). We use their ordinary
perverse normalization. On these charts extension of algebraically
closed fields in characteristic zero and Theorem~\ref{thm:betti-etale}
identify the generic intersection complexes and proper vacuum images
with their Betti counterparts \cite[Expos\'e~XVI, Th\'eor\`eme~4.1]{SGA4}
\cite[\S6.1]{BBD}. Indeed the open lines and their strict boundary
perverse bounds characterize intermediate extension, and proper
pushforward commutes with the field extension.

\emph{Splitting the vacuum translates.}
By Proposition~\ref{prop:bounded-strata} a Betti pole stage meets
finitely many orbits. In the chosen embedding, \(x_0t^a\) has pole
bound \(m\) exactly when \(\langle\chi,a\rangle\geq-m\) for every
weight \(\chi\) of a nonzero component of \(x_0\). These characters
of \(A_X\) and the label set of Proposition~\ref{prop:charts} are the
same in the special fiber. Thus a finite family of normalized tests
meets every orbit of a given pole stage on either fiber. In a punctured
\(H\)-frame the one-pole presentation adds the framed outside bundle
to the Grassmannian point. A union of strata is cut out in the
Grassmannian factor. The star and shriek stratum restrictions and
closed pushforward therefore commute with the normalized pullback on
the Cartesian descent diagrams of Theorem~\ref{thm:gluing-inputs}
\cite[\S\S5.5, 6.2--6.4]{BKV}.

Let \(\iota_g\) denote the inclusion of the orbit of \(Hg\) and let
\(\epsilon_g:\operatorname{Spec}k_0\to BS_g\) be its classifying point.
For a bounded-stage complex \(C\), the normalized coefficient of
\(\iota_g^\diamond C\) at this point is
\((\epsilon_g^!\iota_g^\diamond C)\langle d_g\rangle\), for
\(\diamond\in\{*,!\}\). This normalization sends
\(\omega_{BS_g}\langle-d_g\rangle\) to \(k\) in degree zero.
At a geometric lift on a smooth test stratum of dimension \(d\), choose
a disk frame putting the reduction in position \(Hg\) through the jet
level of \(C\). This trivializes the stabilizer torsor at the lift, so
its classifying map agrees with \(\epsilon_g\) at that level. The
normalized test sends the orbit line to \(k\langle d\rangle\).
Consequently the stalk of the corresponding stratum restriction at the
framed lift, shifted by \(\langle-d\rangle\), has the cohomology of the
same coefficient. These restrictions have lisse cohomology on the
smooth stratum. Evaluating the star restriction for the upper degree
bound and the shriek restriction for the lower degree bound at a
framed lift on each orbit thus detects both glued perverse bounds.

It suffices by additivity to treat an irreducible kernel on its
Schubert bound. On a one-pole output test the vacuum correspondence is
projective, as a closed incidence in a bounded lattice Grassmannian.
In an input frame its source is a Schubert variety over a smooth base
of bundles and its coefficient is the normalized intersection complex,
component by component. In the finite-field case these finite-type
data are defined over a finite residue extension and the coefficient
is pure. Theorem~\ref{thm:projective-splitting} gives geometric
semisimplicity in each perverse degree and the relative hard Lefschetz
isomorphisms on the tests \cite[Theorem~2.1.2 and Corollary~2.2.1]{deC}
\cite[5.3.8, 5.4.5, 5.4.10]{BBD}. The relative Pl\"ucker line in a
faithful representation is linearized under change of disk frame and
gives the local class \(\xi\). Lemma~\ref{lem:multiplicities-projectors}
now gives a finite direct sum of shifted \(I_a\) for \(F_U\) on each
geometric local quotient.

\emph{The vacuum multiplicities.}
For \(f=\eta,s\) let \(m_f(U;a,j)\) be the multiplicity of \(I_{a,f}\) in
\(\pH^j F_{U,f}\). On a test isolating \(a\), its generic summands are
shifts of the closed constant perverse line. Nearby cycles preserve
their split inclusions and retractions. Proposition~\ref{prop:charts}
therefore gives the local lower bound
\(m_s(U;a,j)\geq m_\eta(U;a,j)\). For this same \(U\),
Proposition~\ref{prop:generated} identifies \(\End^0(F_{U,\eta})\)
and \(\End^0(F_{U,s})\) with composition. By
Lemma~\ref{lem:multiplicities-endomorphisms} their semisimple quotients
give
\[
 \sum_{a,j}m_\eta(U;a,j)=\sum_{a,j}m_s(U;a,j).
\]
The sums are finite, so every individual inequality is an equality,
including those with zero generic multiplicity. Write \(m(U;a,j)\)
for the common value. By Theorem~\ref{thm:betti}, for every \(b\) there
are \(U,r\) with \(m(U;b,r)>0\). Thus \(I_{b,f}[-r]\) is a retract of
the single \(F_{U,f}\) in both fibers and belongs to \(\Cb(X)\) by
idempotent completeness. Applying \(T_V\) makes
\((T_V\star I_{b,f})[-r]\) a retract of \(F_{V\otimes U,f}\) by
Theorem~\ref{thm:satake} \cite[Theorems~5.2.9 and~5.3.2]{Zhu}.
Lemma~\ref{lem:multiplicities-endomorphisms} gives a finite split
decomposition also for this convolution.

\emph{Nearby cycles of a chart intersection complex.}
On a smooth one-pole scheme test \(A\) write \(Z_a\) for the relative
stratum of type \(a\). Let \(P_{a,f}\) be the normalized chart pullback
of \(I_{a,f}\). On each smooth component of \(Z_{a,f}\) the orbit line
pulls back to the constant perverse line. The stratum tests preserve
the strict star and shriek bounds on its boundary. Thus
\(P_{a,f}\) is the sum of the ordinary intersection complexes of the
closures of \emph{all} these components, with value zero for an empty
stratum.

Choose \(U,r\) as above for \(b\), taking a pole bound containing the
whole vacuum image. Let \(K_f\) be the chart vacuum image for \(U\).
Proposition~\ref{prop:charts} gives \(\Psi K_\eta\simeq K_s\).
Theorem~\ref{thm:hs} gives perverse exactness on this test
\cite[Theorems~1.7 and~1.9]{HS}. Consequently
for each \(i\) we have an isomorphism of perverse sheaves
\[
 \bigoplus_a(\Psi P_{a,\eta})^{\oplus m(U;a,i)}
 \ \simeq\ \pH^i K_s\
 \simeq\ \bigoplus_a P_{a,s}^{\oplus m(U;a,i)} .
\]
Each term on the left with positive coefficient is semisimple, being a
direct summand of the right side. The relative smoothness of the type
\(a\) locus on these tests applies through every special component.
Indeed on an affine square-zero thickening one keeps its framed disk
in the standard torus position. The outside \(H\)-bundle lifts since
its obstruction is in the second cohomology of a quasi-coherent sheaf
on the affine complement of the pole. Its punctured frame lifts by
smoothness, and Theorem~\ref{thm:trait-descent} glues the lift
\cite[Theorem~1.4.3]{Zhu}. The stratum is locally closed and of finite
presentation, so at the generic point of each component of \(Z_{a,s}\)
we can take a relative open on which \(Z_a\) is closed, smooth and of
constant relative dimension \(d\). There \(P_{a,\eta}\)
is the closed pushforward of \(k\langle d\rangle\) on \(Z_{a,\eta}\).
Smoothness and proper base change for the closed immersion identify its
nearby cycles with the same closed line in the special fiber. It follows
that \(\Psi P_{a,\eta}\) contains the intersection complex of that
component closure. Distinct component closures give distinct simples,
since their dense smooth strata are disjoint. Thus the length of each
term \(\Psi P_{a,\eta}\) is at least the length of \(P_{a,s}\). The
displayed isomorphism exhausts the sum of these lengths with their
positive coefficients. Taking \(i=r\) gives
\[
                       \Psi P_{b,\eta}\simeq P_{b,s}.
\]
This includes \(P_{b,s}=0\). The isomorphism extending the
constant-line identification on the stratum is unique by intermediate
extension. In particular it agrees on overlaps of smooth tests. Enlarging
the pole bound extends a supported vacuum by a closed pushforward, which
also commutes with \(\Psi\).

\emph{Specialization of a modification.}
The Schubert factor in a framed modification satisfies
\(\Psi T_{V,\eta}\simeq T_{V,s}\). One can see this using the diagonal
inclusion above. Its homogeneous space is \(G\) with the two-sided
action, and its open \(B^-\times B\)-orbit has diagonal torus stabilizer.
Its vacuum is the convolution unit. A modification in the output
factor therefore gives the Schubert kernel itself. The one-pole space
here consists of two bundles identified off the pole. Framing the input
bundle to the jet level acting on the Schubert bound identifies the
correspondence with a product of that bound and the smooth base of
framed bundles. On a smooth atlas for this base the chart vacuum is the
normalized smooth pullback of \(T_{V,f}\). Proposition~\ref{prop:charts}
and smooth base change give the claimed identification after this
pullback. Restricting to a frame of the trivial bundle gives it on the
Schubert bound. It extends the prescribed open-line identification for
each irreducible kernel, hence respects changes of frame.

Fix \(b,V\). Choose an input pole bound containing the whole vacuum
image for a witness \(U\) of \(b\), and hence the orbit closure of
\(x_0t^b\) in both fibers. On the Schubert support of \(T_V\), the
modifying matrices and their inverses in a faithful representation
containing the affine embedding have poles bounded by some \(N\).
Increasing the input pole bound by \(N\) bounds the entire supported
output. In the reverse direction the modified vector bundle lies between
the two twists of the output bundle by \(-N[0]\) and \(N[0]\).
Together with the dual inclusions this allows a bounded input bundle
open containing the whole fiber over the chosen output bundle open.
We extend the input sheaf from its closed pole bound in this diagram.
The restriction to the output bundle open then takes the full inverse
image in the proper correspondence.

Take a separated scheme chart \(Y_1\) of the finite jet frame torsor
over the input test and a projective Schubert bound \(Y_2\) carrying
\(T_V\), taking a finite union of bounds if necessary. Both schemes
are of finite presentation over the same \(S\) at \(w\). Write \(Q_{b,f}\) for
the normalized smooth pullback of \(P_{b,f}\) to \(Y_{1,f}\).
On these frames the generic coefficient is
\(Q_{b,\eta}\boxtimes T_{V,\eta}\). Both factors are constructible
with coefficients in \(k\), and \(\ell\) is invertible on \(S\).
Theorem~\ref{thm:cycles-product} on \(Y_1\times_S Y_2\) gives the
first isomorphism in
\[
 \Psi(Q_{b,\eta}\boxtimes T_{V,\eta})
 \simeq \Psi Q_{b,\eta}\boxtimes\Psi T_{V,\eta}
 \simeq Q_{b,s}\boxtimes T_{V,s}.
\]
The second uses smooth base change for the chart intersection complex
and the Schubert identification above. The product map is canonical,
so these identifications agree on overlaps of the frame torsor and
restrict to the chosen output open. They descend by
Theorem~\ref{thm:trait-descent} \cite[Theorem~2.2]{HS}. Proper base
change along the output therefore identifies nearby cycles of the
chart convolution with its special chart convolution.

\emph{Positivity for an arbitrary input.}
Write \(n_f(V;b,a,j)\) for the multiplicity in part (1). Enlarge the
output bound to include \(x_0t^a\). On a test through its globalization
making \(Z_a\) closed and smooth, each generic \(a\)-summand
specializes to a split closed perverse line in the same degree. Only
\(I_{a,s}\) contributes this line to the special decomposition. For
every other label the intermediate extension on the test has no
subobject or quotient supported there. Hence \(n_s(V;b,a,j)\geq
n_\eta(V;b,a,j)\). For each \(U,a\) and each total degree \(j'\),
additivity and tensor convolution
give
\[
 m(V\otimes U;a,j')=
 \sum_{c,i}m(U;c,i)\,n_f(V;c,a,j'-i).
\]
Subtract the two identities for \(s\) and \(\eta\). Each summand of the
difference on the right is nonnegative and their sum is zero. Choosing
\(U,r\) with \(m(U;b,r)>0\) and taking \(j'=j+r\) forces equality at
\((b,a,j)\). The pole bounds and jet levels used here depend on the
objects under test. All the traits on which the argument takes place
were fixed before these choices.

\emph{Generation on bounded stages.}
On an orbit every equivariant local system is constant. Its descent
action on the point factors through the component group of a finite
stabilizer jet, which is trivial by Proposition~\ref{prop:charts}.
Bounded truncation at a finite jet level thus generates the stratum
constructibles from the normalized line. Induct on the number of orbits
in a closed union in the pole stage. For an open orbit with inclusion
\(u\) and closed complement \(\iota\), apply the localization triangle
\[
 u_!u^* I_a\longrightarrow I_a\longrightarrow\iota_*\iota^* I_a
\]
to the intersection complex of that open orbit. Its middle term lies in
the thick subcategory of the translates by vacuum occurrence, and its
last term is constructible on a finite jet model of the boundary, so
lies there by induction. This puts the
extension by zero of the stratum line in that subcategory. The same
triangle for an arbitrary finite constructible now puts the whole
object there, after closed pushforward from the stage. This proves
thick generation of \(\Cb(X)\). Stable colimits include the telescope
splitting an idempotent, and every object of the Ind-completion is a
filtered colimit of objects of \(\Cb(X)\). This gives the second
generation assertion.

\emph{A common split Weil summand.}
Work over a finite field of order \(q\) on which the stated open Cartan
data and compatible tori are rational and split. Give the orbit lines
their normalized constant Weil structures and use the split Satake
lifts, with trivial Weil action on representation multiplicities.
For an orbit intersection complex input, the source in a disk frame
carries the exterior product of the input and Schubert intersection
complexes. The relative Pl\"ucker class is defined over the split field.
The source intersection complex is pure, so
Theorem~\ref{thm:projective-splitting} and
Lemma~\ref{lem:multiplicities-projectors} give Weil degree and support
projectors both for vacua and for these inputs.

For a fixed \(a\) we find two modifications with the same dense output
orbit. Work first over the geometric field. The open orbit map
\(B\to x_0B\) admits a rational section. The connected Borel stabilizer
is split solvable. Its successive additive torsors over the function
field are trivial by affine cohomology, and a multiplicative torsor over
a field is the frame space of a line.
On a dense finite jet open in \(g_1\in J\), the section writes
\[
 x_0t^a g_1=x_0t^\mu d_0(g_1)n(g_1),\qquad
 d_0(g_1)\in T(O),\quad n(g_1)\in (R_uB)(F).
\]
Indeed the constant elements of \(G\) are Zariski dense after extending
the geometric ground field to \(F\), so the generic translate meets
the domain of the section. In its torus and root coordinates, clear
denominators and require the first coefficient of each nonzero
numerator and denominator to be nonzero. This fixes the torus valuation
\(\mu\in X_*(T)\) and bounds the poles of the root coordinates.
Choose \(\nu\in X_*(T)\) sufficiently antidominant that
\(t^{-\nu}n(g_1)t^\nu\in J\) there and \(\sigma=\mu+\nu\) is also
antidominant. The dense outputs of the modification by \(\nu\) from
\(I_a\) then lie in \(x_0t^\sigma J\). For the vacuum, choose arcs
whose constant term is in the domain of the section on the open orbit.
Their torus and root coordinates are integral, with unit torus
coordinates. The modification by \(\sigma\) again has dense outputs
in \(x_0t^\sigma J\). In both cases the input orbit and the open Schubert
cell give a dense subset of the incidence, so its proper image is the
closure of this common orbit. Denote its label by \(c\), and the split
representations for the two input-relative modifications by \(D,E\),
respectively.

Glue the trivial outside \(G\)-bundle with its constant reduction
\(x_0\) to the disk using \(t^\sigma\). This gives a
rational point on the output stratum and a rational lift to a scheme
test by framing the sections of a sufficiently positive twist of its
associated bundle. For either projective chart map \(p\), write
\(d_{\rm src}\) for the dimension of its source components and
\(d_{\rm orb}\) for the dimension of the smooth output stratum on this
test. The source has pure dimension by the framed product description.
Let \(\rho\) be the finite map from the disjoint union of its component
normalizations. The bottom cohomology sheaf of the normalized source
intersection complex is \(\rho_* k(d_{\rm src}/2)\). Indeed, on a
normal component the dense smooth locus is connected in every strict
localization, and the truncations defining intermediate extension
preserve its degree-zero direct image before the normalization shift.
Finite pushforward gives the formula for all components. Proper base
change now gives in degree \(-d_{\rm src}\) the functions on the
geometric connected components of the nonempty \(p\rho\)-fiber, with
twist \((d_{\rm src}/2)\). Constants and averaging split a Weil line in
this permutation space. On the dense output stratum only the \(c\)-block
contributes. Its open line is \(k\langle d_{\rm orb}\rangle\), so the
Weil projectors and middle extension give the retract
\(I_c\langle d_{\rm src}-d_{\rm orb}\rangle\). Write \(h,h'\) for the
resulting shifts in \(T_D\star I_a\) and \(F_E\), respectively.

\emph{The Frobenius operator.}
Write \(\Hom^n(L,L')=\Hom(L,L'[n])\) on the geometric fiber, with its
induced Weil action. Let \(I_a\otimes M[-j]\) be the Weil block of
\(F_U\) in degree \(j\) and support \(\overline{x_0t^aJ}\).
Convolution of the block by \(T_D\) gives the Weil retract
\(I_c\langle h\rangle\otimes M[-j]\) of \(F_{D\otimes U}\).
Composition with the projection from \(F_E\) and the inclusion in
\(F_{D\otimes U}\), using the identity of \(I_c\), gives a
Frobenius-equivariant injection
\[
 M\bigl((h-h')/2\bigr)\ \lhook\joinrel\longrightarrow\
 \Hom^{h'-h+j}(F_E,F_{D\otimes U}).
\]
The reverse split maps recover the coefficient of the identity, proving
injectivity. By Proposition~\ref{prop:vacuum-weights}, Frobenius on
the entire target is \(q^{(h'-h+j)/2}\operatorname{id}\).
The displayed twist multiplies Frobenius on \(M\) by \(q^{(h'-h)/2}\).
Injectivity then gives \((\operatorname{Frob}_q-q^{j/2})M=0\), also
when the multiplicity exceeds one.

With this vacuum calculation, take \(m(U;b,r)>0\). Its balanced
coefficient is trivial and gives a Weil retract
\(I_b\langle-r\rangle\) of \(F_U\). It follows that
\((T_V\star I_b)\langle-r\rangle\) is a Weil retract of \(F_{V\otimes U}\).
On perverse cohomology in degree \(j+r\), the degree-\(j\) coefficient
of \(I_a\) in \(T_V\star I_b\), twisted by \((-r/2)\), is thus a
Frobenius-stable subspace of a space with scalar \(q^{(j+r)/2}\).
Undoing the twist gives the operator \(q^{j/2}\operatorname{id}\).
Twisting the coefficient by \((j/2)\) gives the trivial balanced Weil
space. At an original place with rational split data this argument
uses its own residue-field Frobenius. The identification after choosing
\(w\) above \(v\) suffices for the geometric conclusions (1) and (2).
Over an extension of degree \(e\) of a split field the \(e\)-th power
of Frobenius has scalar \((q^e)^{j/2}\) for the compatible half twist.
\end{proof}

\section{An example in odd orthogonal groups}\label{sec:08-example}

Let $m\geq3$. Over $\mathbb C$, the Levi $H=\mathrm{GL}_m$ in $G=\mathrm{SO}_{2m+1}$
is the centralizer of the Lie algebra element with blocks $1,-1,0$. Thus $X$ is
a smooth affine adjoint orbit with invariant volume. Let $e_1,f_1$ be the first
hyperbolic pair and $z$ the last unit vector. The stabilizer in $H$ of the isotropic
line $L=\mathbb C(e_1-f_1/2+z)$ fixes $e_1,f_1$ by the $z$-coordinate. This
$\mathrm{GL}_{m-1}$ acts on $L^\perp/L$ in the same model, with the class of
$e_1+f_1/2$ replacing $z$. Induction gives a full isotropic flag with trivial
stabilizer. Since $\dim H=\dim(G/B)=m^2$, the corresponding $B$-orbit on $X$ is free and open.

With the ordinary cotangent polarization, Theorem~\ref{thm:betti} realizes each
$I_a$ up to shift as a summand of some $F_V$. These translates generate $\Cb(X)$
thickly and its Ind-completion under stable colimits. Theorem~\ref{thm:uniform}
compares all graded multiplicities on the geometric finite fibers of one arithmetic open
for the split $\mathbb Z[1/2]$-model. The least tensor degree for the standard
$\mathrm{Sp}_{2m}$-module still requires a Betti calculation.

Our planned orthogonal-period companion indexes the $J$-orbits and their intersection
complexes $I_{\mu,\nu}$ by pairs of partitions $(\mu,\nu)$.\footnote{Lin,
Pham and Yu announce a separate companion on spherical and Iwahori
generation~\cite[\S1.3]{LPY}.}
The \emph{length} $\ell(\lambda)$ of a partition counts its nonzero parts and its
\emph{size} $|\lambda|$ is their sum.

\begin{example}\label{ex:orthogonal}
Let $m\geq3$, let $G=\mathrm{SO}_{2m+1}$, and embed $H=\mathrm{GL}_m$ by $h\mapsto\operatorname{diag}(h,h^{-t},1)$ in the hyperbolic model. For $X=H\backslash G$, the general theorems give Betti generation and, on their good arithmetic open, geometric generation and equality of all graded Hecke multiplicities with Betti. In the bipartition parametrization the label $(\mu,\nu)$ has $\ell(\mu)\leq\lceil m/2\rceil$ and $\ell(\nu)\leq\lfloor m/2\rfloor$. Write $W$ for the standard $2m$-dimensional representation of the Langlands dual group. Over $\mathbb C$ the smallest $d\geq0$ for which $I_{\mu,\nu}$ occurs in $T_{W^{\otimes d}}\star\vac$ is
\[
 d=|\mu|+|\nu| .
\]
The family-specific formula and its proof belong to the planned companion paper on this orthogonal period.
\end{example}

\appendix
\section{How the draft was prepared}\label{app:ai}
\subsection{Project and review}\label{app:ai-run}
The Pharos relative Satake project began on 29 November 2026. Its configured model was GPT-6.2-Astra. Seven research workers used the high-effort settings named \texttt{xhigh} and \texttt{max} in the project record. Separate automated verifiers reviewed the proposed proof records. The records for the Betti and arithmetic arguments were accepted on 30 November, at 02:36 and 03:23 UTC respectively. These timestamps describe the automated review. This manuscript is a local draft. No human author, independent human proof review, or funding attribution is recorded for it.

\subsection{Original mathematical brief}\label{app:ai-problem}
The project brief records the operator's two revisions before stating the problem. The linked source is reproduced here as a bibliographic citation.
\begin{quote}
Change the problem target to the narrower BZSV conjecture.

modify the statement using the correct convention. Moreover, let the agent try to prove as much as it can.

Establish Conjecture 7.5.1 of Ben-Zvi, Sakellaridis and Venkatesh, \emph{Relative Langlands Duality}, arXiv:2409.04677v1. Use the split hyperspherical dual pair and distinguished polarization of \S{}7.0.1, with the grading and shearing specified in \S{}7.5. The target includes both the small and large categorical equivalences and their required compatibility with pointings, Hecke actions, Galois actions and Poisson structures, as stated in the conjecture.

Use the bounded-support convention for the small automorphic category. On the loop quotient, take the idempotent-complete stable category generated by equivariant constructible sheaves extended by zero from bounded stages. For the split torus group period this means support on finitely many valuations. Take the large automorphic category to be its Ind-completion. On the spectral side use the prescribed equivariant perfect category and its Ind-completion.

Pursue the general statement and prove as much of it as possible. Where the general case remains open, record verified partial theorems with their precise hypotheses, the equivalences and compatibilities established, and the remaining gaps.

Project copy of the paper, \S\S7.0.1 and 7.5 \cite{BZSV}.
\end{quote}

\subsection{Operator guidance}\label{app:ai-guidance}
On 29 November the operator commissioned the project and directed it to the local conjecture of Ben-Zvi, Sakellaridis and Venkatesh. On 30 November the operator fixed the bounded-support convention, requested verified partial results and precise remaining gaps, and asked that categorical shorthand be read charitably. The final writing instruction paused exploration and selected the two homogeneous generation statements. It requested an explicit partial-trace calculation, uniform control of the exceptional primes, a comparison with the work of Lin, Pham and Yu, and a local proof-reviewed draft. The operator subsequently reserved the proof of the odd orthogonal example, its explicit dual and its full categorical comparison for a separate manuscript.

\end{document}